\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=14pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,needspace}
\usepackage{enumitem,fancyhdr,xcolor}
\definecolor{ink}{HTML}{153B51}
\definecolor{deep}{HTML}{006358}
\usepackage[bookmarksnumbered,colorlinks,linkcolor=ink,citecolor=deep,urlcolor=deep,
 pdftitle={Strong laws under adaptive sampling in Banach spaces and their endpoint geometry},
 pdfauthor={Sen Zhang}]{hyperref}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,topsep=4pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\mathbb{P}}
\newcommand{\V}{\mathbb{V}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\F}{\mathcal{F}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\mt}{\operatorname{mt}}
\newcommand{\Rad}{C^{\mathrm{rad}}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\wh}{\mathrm{WH}}
\newcommand{\law}{\mathcal{L}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\shead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\small\color{deep}\textsc{Preprint}\enspace\textperiodcentered\enspace
Version 2\enspace\textperiodcentered\enspace January 1, 2027\par}
\vspace{10pt}
{\LARGE\bfseries\color{ink}Strong laws under adaptive sampling\\[4pt]
in Banach spaces and their endpoint geometry\par}
\vspace{10pt}
{\large Sen Zhang\par}
\vspace{3pt}
{\small Nanjing University of Industry Technology, Nanjing, Jiangsu, China\par}
{\small\texttt{szhang@niit.edu.cn}\par}
\end{center}
\begin{abstract}
At each step a sampler chooses a centered law on a separable
Banach space from a weakly compact family, using past observations.
For \(1\le p<2\) and finite Choquet \(p\)-moment, we identify the
largest almost sure limsup of \(\|S_n\|/n^{1/p}\) attainable by
one strategy. It equals the limsup of the normalized optimal
expectations at finite horizons. With finite Choquet \(pr\)-moment,
\(r\ge1\), this value is also the convergence threshold for the
maximal Baum--Katz series with weights \(n^{r-2}\).
For \(1<p<2\), the strong law for all bounded families characterizes
weak Haar type \(p\). For all families with finite Choquet
\(p\)-moment it characterizes a signed tree inequality with i.i.d.\
radii revealed before the signs. Two reflexive spaces place this
condition strictly between martingale type \(p\) and weak Haar
type \(p\). On the coordinate axes of \(\ell_1\) we compute the
feedback optimum, prove a strict gap for every fixed independent
plan and exhibit both possible outcomes at the threshold.
\end{abstract}
\noindent{\small\raggedright\textit{2020 Mathematics Subject Classification.} Primary 60F15, 60B12. Secondary 46B09, 46B20, 60G42.\\
\textit{Keywords.} Strong law of large numbers, Adaptive sampling, Sublinear expectation, Complete convergence, Martingale type, Weak Haar type.\par}

\section{Introduction and main results}\label{sec:intro}

Consider two symmetric laws in \(\ell_1^2\), supported respectively
on \(\{\pm(1,0)\}\) and \(\{\pm(0,2)\}\). In three independent steps
a prescribed sequence using the second law \(0,1,2,3\) times gives
expected terminal norm \(3/2,3,3,3\), respectively. Now use the
second law twice. If the two steps cancel, use it again. Otherwise
switch to the first law. The two cases have equal probability and
terminal norms 2 and 5. Feedback therefore achieves \(7/2\).

What does such a gain at a fixed horizon tell us about a single
infinite trajectory? Optimizing separately for each terminal time
can give mutually incompatible strategies.

We answer this question at the scale \(n^{1/p}\), \(1\le p<2\).
The first result converts a sequence of finite-horizon values into
an attainable almost sure upper limit. Its zero case is the strong
law. We then ask when the limit must vanish for every family in a
given moment class. This second question distinguishes two geometric
properties of the space, even when the space is reflexive.

\shead{The model}
Throughout, \(B\) is a real separable Banach space, and \(\cP\) is a
nonempty weakly compact set of Borel probabilities on \(B\). Weak
convergence refers to the norm topology on \(B\). On \(B^{\mathbb N}\)
write \(X_k\) for the coordinates, \(\F_k=\sigma(X_1,\ldots,X_k)\),
\(S_k=\sum_{i\le k}X_i\), \(S_0=0\), and \(S_n^*=\max_{k\le n}\|S_k\|\).
Let \(\cQ(\cP)\) consist of all probabilities under which
\[
 \law(X_k\mid\F_{k-1})\in\cP\quad\text{almost surely for each }k.
\]
This includes the first marginal. We call this the feedback class, and set
\[
 \V(A)=\sup_{Q\in\cQ(\cP)}Q(A),\qquad
 b_n=\sup_{Q\in\cQ(\cP)}\E_Q\|S_n\|.
\]
At this stage \(b_n\) may equal \(+\infty\).
Unless specified otherwise, every law has a finite first moment and
Bochner mean zero. A statement holds quasi-surely if its Borel
exceptional set has \(\V\)-probability zero. The upper probability
throughout is that of the specified feedback class.

Put \(t_n=n^{1/p}\). The common tail and its Choquet moments are
\begin{equation}\label{envelope}
 T(t)=\sup_{\mu\in\cP}\mu(\|x\|>t),\qquad
 I_s=\int_0^\infty s t^{s-1}T(t)\dd t \quad(s>0).
\end{equation}
The supremum precedes integration. To see why this matters, put
mass \(2^{-jp}/j\) equally on \(\pm2^j\) and the remaining mass
at zero, for each \(j\ge1\). Adjoin the point mass at zero.
This weakly compact family on the line has uniformly integrable \(p\)-th
powers. Nevertheless \([2^{j-1},2^j)\) contributes at least
\((1-2^{-p})/j\) to \(I_p\).

\shead{One family}
For \(r\ge1\) consider the maximal Baum--Katz series \cite{Baum}
\begin{equation}\label{bk}
 K_{p,r}(x)=\sum_{n\ge1} n^{r-2}\V(S_n^*>x t_n),\qquad x>0 .
\end{equation}
Define the extended number
\begin{equation}\label{limitvalue}
 \Lambda_p(\cP)=
 \begin{cases}
  \displaystyle\limsup_{n\to\infty} b_n/t_n,& I_p<\infty,\\
  +\infty,& I_p=\infty.
 \end{cases}
\end{equation}

\Needspace{14\baselineskip}
\begin{theorem}[Attainable upper limit]\label{fixed}
For \(1\le p<2\), every \(Q\in\cQ(\cP)\) satisfies
\begin{equation}\label{attain}
 \limsup_{n\to\infty}\frac{\|S_n\|}{t_n}\le\Lambda_p(\cP)
 \qquad Q\text{-almost surely}.
\end{equation}
There exists a single \(Q_*\in\cQ(\cP)\) under which equality
holds almost surely. If \(I_p<\infty\), one may choose \(Q_*\)
and deterministic \(N_j\uparrow\infty\) so that
\(\|S_{N_j}\|/t_{N_j}\to\Lambda_p(\cP)\) almost surely under \(Q_*\).
Moreover, for every \(r\ge1\),
\begin{equation}\label{threshold}
 \inf\{x>0:K_{p,r}(x)<\infty\}
 =
 \begin{cases}
  \Lambda_p(\cP),& I_{pr}<\infty,\\
  +\infty,& I_{pr}=\infty,
 \end{cases}
\end{equation}
where \(\inf\varnothing=+\infty\).
\end{theorem}

Write \(\SL_p(\cP)\) for \(S_n/t_n\to0\) quasi-surely.
The event in \eqref{attain} depends only on the coordinates.
The upper bound for every law and equality for one law give the
first equivalence below. For the second use also that \(K_{p,r}\)
is nonincreasing on \((0,\infty)\).
\begin{align}
 \SL_p(\cP)&\iff I_p<\infty\ \text{and}\ b_n=o(t_n),\label{sl}\\
 K_{p,r}(x)<\infty\text{ for all }x>0
 &\iff I_{pr}<\infty\ \text{and}\ b_n=o(t_n).\label{allthresholds}
\end{align}
For \(r=1\) these criteria coincide. In \eqref{sl} one can replace
the growth condition by the uniform weak law
\begin{equation}\label{uniform}
 \V(\|S_n\|>\eta t_n)\longrightarrow0\qquad(\eta>0).
\end{equation}
The supremum over strategies is taken at each \(n\). Under
\(I_p<\infty\), even convergence in probability to zero under
each \(Q\in\cQ(\cP)\) implies \eqref{uniform}, by the deterministic
subsequence in Theorem~\ref{fixed}. Section~\ref{sec:classical}
gives the proof and the comparison with the i.i.d.\ case.

For \(1<p<2\), even families with a common compact support can
have \(0<\Lambda_p<\infty\). Section~\ref{sec:axes} shows that
the norm distributions alone do not determine \(\Lambda_p\),
and that its value alone does not decide convergence at equality.

\shead{The strong law across families}
For classical i.i.d.\ sums, testing all centered laws with a
finite \(p\)-moment detects Rademacher type \(p\)
\cite{deA,LLR}. With feedback the answer depends on whether the
steps have a common bound. Call a family \emph{bounded} if some
ball about zero carries all its laws.
Write \(\mt(B)\) for the supremum of the \(s\in[1,2]\) such that
\begin{equation}\label{mt}
 \norm{\sum_{i=1}^n d_i}_{L^s(B)}
 \le C\left(\sum_{i=1}^n\E\|d_i\|^s\right)^{1/s}
\end{equation}
holds for all finite martingale difference sequences, with a uniform constant. This property is
martingale type \(s\). Restriction to \(d_i=\eps_i x_i\) for deterministic
vectors and independent fair signs defines Rademacher type \(s\). We use \(\eps_i\) for independent fair signs
throughout. A dyadic difference has the form
\(d_i=\eps_i v_i(\eps_1,\ldots,\eps_{i-1})\).
For \(1<p<2\), weak Haar type \(p\) means
\begin{equation*}\tag{\(\wh_p\)}\label{weak}
 \norm{\sum_{i=1}^n d_i}_{L^2(B)}
 \le C n^{1/p-1/2}\left(\sum_{i=1}^n\E\|d_i\|^2\right)^{1/2}
 \qquad\text{for all dyadic differences}.
\end{equation*}
This is the square-sum convention in \cite[p.~3]{Wen}. For later use put
\begin{equation}\label{a}
 a_n=\sup_{\|v_i\|\le1}\E\norm{\sum_{i=1}^n\eps_i v_i(\eps_{<i})},
 \qquad A_p=\sup_{n\ge1}a_n/t_n .
\end{equation}
Here and below \(\eps_{<i}\) denotes the signs before time \(i\).
In the next test the length of a step is itself random.
For \(1<p<2\), take any i.i.d.\ finitely valued nonnegative radii
\(R_1,\ldots,R_n\), independent of the signs. At time \(i\) reveal
\(R_i\), choose a direction in the unit ball and then reveal \(\eps_i\).
Consider the uniform inequality
\begin{equation*}\tag{\(\mathrm R_p\)}\label{rad}
 \E\norm{\sum_{i=1}^n\eps_iR_i v_i}
 \le C(n\E R_1^p)^{1/p},\qquad
 v_i=v_i(R_{\le i},\eps_{<i}),\quad \|v_i\|\le1 .
\end{equation*}
The law of the radii may vary from test to test. Within one test it
must be the same at every step.

\begin{theorem}[Two universal strong laws]\label{main}
Let \(1<p<2\). All families below are weakly compact and centered.
\begin{enumerate}
\item Every bounded family satisfies \(\SL_p\) if and only if
\(B\) has weak Haar type \(p\), equivalently \(A_p<\infty\).
\item Every family with \(I_p<\infty\) satisfies \(\SL_p\)
if and only if \(B\) satisfies \eqref{rad}.
\end{enumerate}
In each necessity assertion it suffices to test countable
families of symmetric, finitely supported laws. In \textup{(i)}
one may further require a common compact support.
The supremum of the admissible exponents in either part, including
\(p=1\), is \(\mt(B)\).
\end{theorem}

The moment assumption in \textup{(ii)} permits occasional large
steps. A single radius distribution must account for them at
every time. Martingale type allows the step sizes
to be prescribed separately in time.

\begin{theorem}[Strict separation at the endpoint]\label{endpoint}
For each \(1<p<2\) the implications
\[
 \text{martingale type }p
 \quad\Longrightarrow\quad\eqref{rad}
 \quad\Longrightarrow\quad\eqref{weak}
\]
are strict, even among separable reflexive real Banach spaces.
More precisely, there are such spaces \(X\) and \(Y\), both
with martingale type index \(p\), for which
\begin{enumerate}
\item \(X\) satisfies \eqref{rad} but fails martingale type \(p\)
even on dyadic differences with deterministic norms.
\item \(Y\) satisfies \eqref{weak} but fails Rademacher type \(p\),
which is necessary for \eqref{rad}.
\end{enumerate}
\end{theorem}

The distinction is visible in the strong law itself. At their
common index both spaces pass every bounded test. The space \(X\)
still passes every test with \(I_p<\infty\). In \(Y\) one such
family admits a strategy with infinite normalized limsup. In
Section~\ref{sec:ind} we return to the opening example and ask
how much of this behavior survives if all laws are chosen in advance.

\shead{Classical results and feedback}
For a single law, the strong law is equivalent to a finite
\(p\)-moment and convergence in probability
\cite[Theorem~1.1]{LQR}. See also \cite{deA} and the type
assumption in \cite{AV} for \(1<p<2\).
For terminal probabilities with weights \(1/n\), see
\cite{LZR} for the zero case and \cite[Theorems~2 and~3]{LRV}
for the relation between the threshold and the i.i.d.\ limsup.
The i.i.d.\ upper limit in \eqref{attain}, with equality, follows
from Einmahl and Li \cite[Theorem~5]{EL} when \(I_p<\infty\).
With several laws each horizon can have its own optimizer.
The issue is to control all feedback strategies and realize the
optimal limsup along one of them.

Our model implements Peng's one-sided independence \cite{Peng}
by iterated upper integrals. For kernels on real product spaces
see \cite{GLL}. For scalar strong laws and complete convergence
under sublinear expectations see \cite{Chen,ZL,Zhang,Song,Xu,Feng,WW}.
Vector inequalities appear in \cite{LH,Sey}, and Banach-valued
martingale deviations in \cite{Gir}. The single-threshold converse
in \cite{ZZH} includes the scalar i.i.d.\ maximal probability series.

\shead{Relation to other manuscripts}
The author's operator estimates \cite{WeakHaar} already imply
Proposition~\ref{geo} and address \cite[Problem~2]{Wen}.
Here the space \(Y\) answers \cite[Problem~1]{Wen}. For related
results on tree growth see \cite{Wen,SST,RS}.
The finite-tree recursion and scalar comparison come from
\cite{CommonTails}. We prove the estimates needed here, compare
the radius and common-tail tests at each depth and use \(X\) to
answer Question~5.9 of that manuscript. The model also occurs in
\cite{Comp}, which studies excess moments under mean uncertainty.

The earlier version \href{https://hexagonmath.org/2612.12939v1}{Hexagon
2612.12939v1} contained the zero-limit criteria, the two universal
strong laws and the separating spaces. Theorem~\ref{fixed} strengthens
the fixed-family result to exact attainment and identifies the
threshold for maximal \emph{probabilities}. Section~\ref{sec:axes}
computes the feedback value for an axis family and determines what
can happen at equality.

\section{From finite horizons to one infinite strategy}\label{sec:tails}

A large jump and a sequence of small aligned steps affect the
normalized sum in different ways. To separate them we replace
the vector sum by a deterministic optimal value and a scalar
martingale. The comparison is one-sided for arbitrary strategies
and exact at the terminal time for a maximizing strategy.

\subsection{The optimal value and its fluctuations}\label{sec:kernels}
For a bounded Lipschitz function \(\varphi\) on \(B^n\), with the sum
metric, set \(\varphi_n=\varphi\) and proceed backwards by
\[
 J_k(h,\mu)=\int\varphi_k(h,x)\,\mu(\dd x),\qquad
 \varphi_{k-1}(h)=\sup_{\mu\in\cP}J_k(h,\mu).
\]
Here \(h\in B^{k-1}\). The value \(\widehat{\E}\varphi=\varphi_0\)
defines the sublinear expectation with identical one-step upper
distributions and independence of the next coordinate from the past.

\Needspace{8\baselineskip}
\begin{lemma}\label{repr}
For nonempty weakly compact \(\cP\), without centering,
\[
 \widehat{\E}\varphi=\max_{Q\in\cQ(\cP)}\E_Q\varphi .
\]
This also holds for globally Lipschitz \(\varphi\) if
\(\lim_{t\to\infty}\sup_\mu\int_{\|x\|>t}\|x\|\mu(\dd x)=0\).
\end{lemma}
\begin{proof}
Backward induction preserves the Lipschitz constant in the history.
For a fixed history the integral is weakly continuous on \(\cP\).
For an unbounded payoff, its absolute value at a fixed history
is bounded by \(C_h+L\|x\|\), where \(L\) is its Lipschitz
constant. Truncating the values therefore gives uniform convergence
of the integrals on \(\cP\). Changing the history costs at most
\(L\) times the distance, uniformly in the law. This proves joint
continuity of \(J_k\) and attainment of the maximum. The same
first-moment bound makes the finite-horizon payoffs integrable
under each admissible law.

Let \(D(h)\) be the compact set of maximizers. For each fixed nonempty
compact \(K\subset\cP\) the event \(D(h)\cap K\ne\varnothing\) is
closed, by comparing the maxima on \(K\) and \(\cP\). Cover the compact
metric space \(\cP\) by finitely many nonempty compact sets and refine
each recursively, with diameters at depth \(j\) at most \(2^{-j}\).
At each stage choose the first child meeting \(D(h)\). This is
a Borel choice among finitely many sets. The selected sets are
nested and their diameters tend to zero, so fixed representatives
converge to a Borel selector in \(D(h)\). Evaluation of a probability
measure on a Borel set is Borel, giving the required kernels. Extend
past \(n\) with one fixed admissible law and use the Ionescu--Tulcea
theorem. Iterated conditioning gives equality for this law and the
upper bound for every admissible law.
\end{proof}

A conditional law specified on a larger filtration can become a mixture
on passing to the coordinate history. This matters for nonconvex
\(\cP\). In constructions below we either specify the kernels on the
observed histories or include the needed mixtures.

For finite trees the value recursion and a scalar martingale
comparison appear in \cite[Lemma~2.2 and Theorem~2.4]{CommonTails}.
Here we need measurable maximizers for a compact set of laws and
equality along their path law, since we will restart these policies.

The envelope \(T\) in \eqref{envelope} decreases to zero by tightness
and is right continuous. Indeed each individual tail is right
continuous and a near maximizer at \(t\) gives the required lower
bound at \(t+\delta\). Let \(W\ge0\) have \(\Prb(W>t)=T(t)\). Then
\(I_s=\E W^s\) by the layer-cake formula. For every \(Q\) the
conditional norm tails are bounded by those of \(W\) simultaneously
at all thresholds, using a conditional probability kernel. In
particular, the expectations of \(\|X_i\|^p\ind_{\{\|X_i\|>t\}}\)
are bounded by \(\E[W^p\ind_{\{W>t\}}]\), uniformly in \(i,Q\).
For any \(c,r>0\) we will use
\begin{equation}\label{tailseries}
 \sum_{n\ge1} n^{r-1} T(c t_n)<\infty \iff I_{pr}<\infty .
\end{equation}
Indeed, for \(z\ge2\) the sum \(\sum_{1\le n<z}n^{r-1}\) is
between two positive multiples of \(z^r\) depending only on \(r\),
by integral comparison. It is bounded for \(0\le z<2\). Substitute
\(z=(W/c)^p\) and take expectations.

Assume now \(I_p<\infty\). In particular the first moments are
uniformly integrable, and we can apply the recursion to the
terminal norm. Define
\[
 U_0(x)=\|x\|,\qquad
 U_{m+1}(x)=\max_{\mu\in\cP}\int U_m(x+y)\,\mu(\dd y).
\]
All \(U_m\) are convex and 1-Lipschitz and dominate the norm by Jensen's
inequality. Lemma~\ref{repr} gives \(U_n(0)=b_n\). Fix \(n,Q\) and use
\(\E_{i-1}\) for conditional expectation under \(Q\). Put
\begin{align}
 g_i(y)&=U_{n-i}(S_{i-1}+y)-U_{n-i}(S_{i-1}),\qquad
 D_i=g_i(X_i)-\E_{i-1}g_i(X_i),\notag\\
 L_k&=\sum_{i\le k}D_i,\qquad L_0=0 . \label{noise}
\end{align}
At step \(i\) the conditional drift of the process
\((U_{n-k}(S_k))_{k=0}^n\) is
\[
 \int U_{n-i}(S_{i-1}+y)\,\law(X_i\mid\F_{i-1})(\dd y)
      -U_{n-i+1}(S_{i-1})\le0 .
\]
Subtracting the drift gives exactly \(D_i\) for the martingale
increment. Since \(U_{n-k}(S_k)\ge\|S_k\|\), we obtain
\begin{equation}\label{comparison}
 S_n^*\le b_n+\max_{0\le k\le n} L_k,\qquad
 \|S_n\|=b_n+L_n\quad\text{under maximizing kernels}.
\end{equation}
Here the equality follows because each drift vanishes. Since
\(|g_i(y)|\le\|y\|\), if every law is supported in the ball of
radius \(R\) about zero then \(|D_i|\le2R\). The scalar
maximal Azuma inequality yields, for \(R,t>0\),
\begin{equation}\label{az}
 \V(S_n^*>b_n+t)\le \exp\{-t^2/(8nR^2)\}.
\end{equation}
The same argument for independent observations with specified laws
uses their respective integrals at the successive steps and starts
at that plan's expected terminal norm.

\subsection{A bound on geometric sequences}\label{sec:noise}

The variables \(L_k\) depend on the terminal horizon \(n\) and
on \(Q\). The following estimate is uniform in \(Q\).

\begin{lemma}\label{geometric}
Let \(1\le p<2\) and \(I_p<\infty\). For each \(\eta>0\) the numbers
\[
 u_n(\eta)=\sup_{Q\in\cQ(\cP)}
       Q\left(\max_{k\le n}|L_k|>\eta t_n\right)
\]
tend to zero. For every \(a>1\), \(\sum_{j\ge0}u_{\lceil a^j\rceil}(\eta)<\infty\).
\end{lemma}
\begin{proof}
In \eqref{noise} replace \(g_i(X_i)\)
by \(g_i(X_i)\ind_{\{\|X_i\|\le y\}}\) and recenter, giving
\(L_k^{(y)}\). Its differences are bounded by \(2y\), and their
conditional variances are at most \(v(y)=\E(W\wedge y)^2\).
Indeed, variance is bounded by the uncentered second moment
and \(|g_i(X_i)|\ind_{\{\|X_i\|\le y\}}\le\|X_i\|\wedge y\).
This last bound is increasing in the norm, so tail domination applies.
Write \(h(y)=\E[W\ind_{\{W>y\}}]\). Outside an event of probability
at most \(nT(y)\), only the removed conditional means remain, so
\[
 \max_{k\le n}|L_k-L_k^{(y)}|\le nh(y),\qquad
 nh(c t_n)/t_n\le c^{1-p}\E[W^p\ind_{\{W>c t_n\}}]\longrightarrow0 .
\]
For \(y=t_n\), the maximal inequality applied to the square
of the truncated martingale gives, eventually,
\begin{equation}\label{small}
 u_n(\eta)\le nT(t_n)+4n v(t_n)/(\eta^2 t_n^2).
\end{equation}
Both terms tend to zero by dominated convergence, since
\(n(w\wedge t_n)^2/t_n^2\le w^p\) and \(p<2\).
For \(m_j=\lceil a^j\rceil\) we have
\[
 \sum_{j\ge0}m_j\left(\ind_{\{w>t_{m_j}\}}
  +\min\{1,w^2/t_{m_j}^2\}\right)\le C_{a,p}w^p .
\]
For \(a^j\le w^p\) sum \(2m_j\le4a^j\). For \(a^j>w^p\)
the indicator vanishes and the second term is at most
\(w^2 a^{j(1-2/p)}\). Its geometric tail is \(O_{a,p}(w^p)\),
also for \(0\le w<1\) since then \(w^2\le w^p\).
Integrate with \(w=W\) and apply \eqref{small}.
\end{proof}

\subsection{The upper limit and its attainment}

\begin{proof}[Proof of Theorem~\ref{fixed}, first assertion]
Suppose first that \(I_p=\infty\). For every integer \(j\ge1\),
\eqref{tailseries} gives \(\sum_n T(2jt_n)=\infty\).
Choose successive disjoint finite blocks of indices with sum
at least \(2j\) in block \(j\). At each index in this block choose
a law giving probability at least \(T(2jt_n)/2\) to
\(\{\|X_n\|>2jt_n\}\). Under their independent product the
probability of no such jump in the block is at most \(e^{-j}\).
Eventually every block has a jump almost surely. One of the
two adjacent partial sums then has norm exceeding \(jt_n\).
The earlier sum, if used, has a smaller normalizing factor.
The jump indices go to infinity, proving attainment of \(+\infty\).

Now let \(I_p<\infty\) and put \(\Lambda=\Lambda_p(\cP)\).
If \(\Lambda<\infty\), fix \(a>1\), \(m_j=\lceil a^j\rceil\).
By \eqref{comparison}, Lemma~\ref{geometric} and Borel--Cantelli,
under every admissible law
\[
 \limsup_j S_{m_j}^*/t_{m_j}\le\Lambda\quad\text{almost surely}.
\]
For \(m_{j-1}<n\le m_j\), divide \(S_{m_j}^*\) by \(t_{m_{j-1}}\)
to obtain the upper bound \(a^{1/p}\Lambda\) for the limsup.
Taking \(a=1+1/l\) for integers \(l\to\infty\) uses only a
countable intersection of full-measure events under each \(Q\).
For \(\Lambda=\infty\) the upper bound is automatic.

To attain the bound, set \(N_0=0\). Choose block lengths \(n_j\)
successively, putting \(N_j=N_{j-1}+n_j\), so that
\[
 n_j\ge j(1+N_{j-1}),\qquad
 u_{n_j}(1/j)\le2^{-j},\qquad
 j N_{j-1}I_1/t_{n_j}\le 2^{-j},
\]
and \(b_{n_j}/t_{n_j}\to\Lambda\). Once the previous lengths are
fixed, all three displayed requirements hold for every sufficiently
large length, by Lemma~\ref{geometric}. We can therefore choose
successive terms of a deterministic subsequence realizing the limsup,
even when that limsup is infinite.
On block \(j\) use the maximizing kernels of length \(n_j\)
started from zero and evaluated on that block's history alone.
These are Borel kernels of the observed past. Their concatenation
defines one law \(Q_*\in\cQ(\cP)\).

Conditional on the past at \(N_{j-1}\) the block has its maximizing
law. By the equality in \eqref{comparison} its displacement has
norm within \(t_{n_j}/j\) of \(b_{n_j}\) except with probability
at most \(2^{-j}\). Also
\(\E_{Q_*}\|S_{N_{j-1}}\|\le N_{j-1}I_1\), so Markov's inequality
bounds the probability that the previous sum exceeds \(t_{n_j}/j\)
by \(2^{-j}\). The sum of the two error probabilities over all
blocks is finite. Borel--Cantelli and the reverse triangle
inequality give, almost surely for all large \(j\),
\[
 \left|\|S_{N_j}\|-b_{n_j}\right|\le 2t_{n_j}/j .
\]
Here \(1\le t_{N_j}/t_{n_j}\le(1+1/j)^{1/p}\). Thus the
normalized norms along these endpoints converge almost surely to
\(\Lambda\), also when \(\Lambda=\infty\). This gives equality
in \eqref{attain} for the concatenated law.
\end{proof}

\subsection{The threshold for maximal complete convergence}

\begin{proof}[Proof of \eqref{threshold}]
Suppose \(K_{p,r}(x)<\infty\) for some \(x>0\).
For any \(Q\in\cQ(\cP)\), Tonelli's theorem and
\(1/n\le n^{r-2}\) give
\[
  \sum_{n\ge1}\frac1n\ind_{\{S_n^*>xt_n\}}<\infty
  \quad Q\text{-almost surely}.
\]
Fix \(y>x\) and choose \(\delta>0\) with \(x(1+\delta)^{1/p}<y\).
If \(\|S_n\|>yt_n\), every \(k\) from \(n\) through
\(\lfloor(1+\delta)n\rfloor\) satisfies \(S_k^*>xt_k\).
The harmonic weight of this interval is at least
\(\delta/(1+\delta)\). Infinitely many such \(n\) would give
infinitely many disjoint intervals by successive selection.
Taking \(y\downarrow x\) through a sequence gives an almost sure
upper limit at most \(x\). Apply this to the attaining law to obtain
\(\Lambda_p(\cP)\le x\), in particular \(I_p<\infty\).

It follows that \(nT(ct_n)\to0\) for each \(c>0\), since
\(nT(ct_n)\le c^{-p}\E[W^p\ind_{\{W>ct_n\}}]\).
At each horizon use \(n\) copies of a single law approaching the
supremum at \(2x t_n\). Since \(\max_{i\le n}\|X_i\|\le2S_n^*\),
\[
 \V(S_n^*>x t_n)\ge1-(1-T(2x t_n))^n\ge \tfrac12 nT(2x t_n)
\]
eventually. For the last inequality use \(1-e^{-u}\ge u/2\)
for small \(u=nT(2xt_n)\). Multiplication by \(n^{r-2}\) and
\eqref{tailseries} now give \(I_{pr}<\infty\).

Conversely assume \(I_{pr}<\infty\) and \(x>\Lambda=\Lambda_p(\cP)\).
This gives \(I_p<\infty\) by the moment bound for \(W\).
If \(r=1\), choose \(a>1\) and \(\eta>0\) with
\(xa^{-1/p}>\Lambda+2\eta\), and put \(m_j=\lceil a^j\rceil\). For large \(j\),
\(x t_{m_{j-1}}\ge b_{m_j}+\eta t_{m_j}\).
On the entire range \(m_{j-1}<n\le m_j\), \eqref{comparison}
therefore bounds \(\V(S_n^*>xt_n)\) by \(u_{m_j}(\eta)\).
The weights \(1/n\) have bounded sum on each range. Apply
Lemma~\ref{geometric}.

For \(r>1\) we need a faster bound. Suppose real martingale
differences \(\xi_i\) satisfy \(|\xi_i|\le b\), \(b>0\), and
\(\sum_{i\le n}\E_{i-1}\xi_i^2\le v\) almost surely. The probability
that their partial sums reach or exceed \(z>0\) by time \(n\) is at most
\begin{equation}\label{bennett}
 \exp\{z/b-(z/b+v/b^2)\log(1+bz/v)\}
 \le (ev/(bz))^{z/b},
\end{equation}
with value zero for \(v=0\), when all differences vanish almost surely.
For \(v>0\) and \(\lambda\ge0\), the exponential series gives
\(\E_{i-1}\exp(\lambda \xi_i)\le
\exp((e^{\lambda b}-1-\lambda b)\E_{i-1}\xi_i^2/b^2)\).
Here the terms of order \(k\ge2\) use
\(\E_{i-1}|\xi_i|^k\le b^{k-2}\E_{i-1}\xi_i^2\).
Put \(\psi(\lambda)=(e^{\lambda b}-1-\lambda b)/b^2\). By the
conditional bound the process
\[
 M_k=\exp\!\left\{\lambda\sum_{i=1}^k\xi_i
       -\psi(\lambda)\sum_{i=1}^k\E_{i-1}\xi_i^2\right\},
 \qquad 0\le k\le n,
\]
is a nonnegative supermartingale with \(M_0=1\). Let \(\tau\)
be the first \(k\le n\) with \(\sum_{i=1}^k\xi_i\ge z\), taking
\(\tau=\infty\) if there is no such \(k\). Since \(\psi(\lambda)\ge0\),
bounded stopping gives
\[
 1\ge\E M_{\tau\wedge n}
 \ge\Prb(\tau\le n)\exp\{\lambda z-\psi(\lambda)v\}.
\]
Take \(\lambda=b^{-1}\log(1+bz/v)\). The second inequality in
\eqref{bennett} follows by dropping the nonpositive term
\(-(v/b^2)\log(1+bz/v)\) and using \(\log(1+bz/v)\ge\log(bz/v)\).

Take \(d=(x-\Lambda)/3\), \(z=dt_n\), \(y=ct_n\),
\(b=2y\) and \(V_n=n v(y)\), with \(v(y),h(y)\) as in the proof
of Lemma~\ref{geometric}. For each fixed \(c>0\), eventually
\(b_n+nh(y)\le(x-d)t_n\). Outside the large-jump event of
probability at most \(nT(y)\), \eqref{comparison} shows that
\(S_n^*>xt_n\) forces \(\max_{k\le n}L_k^{(y)}>z\).
Apply \eqref{bennett} to the differences of \(L^{(y)}\)
with \(v=V_n\) to obtain
\[
 \V(S_n^*>xt_n)\le nT(y)+(eV_n/(bz))^{z/b}.
\]
For \(s=\min(pr,2)>p\) we have \(v(y)\le y^{2-s}I_s\).
Thus \(V_n/(bz)\le C_{c,d,s} I_s n^{-(s/p-1)}\).
Since \(z/b=d/(2c)\), choose \(c\) so small that
\((s/p-1)d/(2c)>r-1\).
The second term is then summable with weight \(n^{r-2}\),
and the first is covered by \eqref{tailseries}.
Thus convergence holds at every \(x>\Lambda\) when \(I_{pr}<\infty\).
The necessary bounds above also handle the empty convergence set.
No assertion at \(x=\Lambda\) is needed to compute the infimum.
\end{proof}

\subsection{The uniform weak law and the i.i.d. case}\label{sec:classical}

Suppose \(I_p<\infty\). If \(b_n=o(t_n)\), then for large \(n\)
\eqref{comparison} bounds \(\V(\|S_n\|>\eta t_n)\) by
\(u_n(\eta/2)\), which tends to zero by Lemma~\ref{geometric}.
Conversely, if \(b_n\ge2\eta t_n\) on a subsequence for some
\(\eta>0\), use the maximizing law for each such \(n\).
The terminal equality in \eqref{comparison} gives
\[
 \V(\|S_n\|>\eta t_n)\ge 1-u_n(\eta/2)\longrightarrow1
 \quad\text{along that subsequence}.
\]
This proves the equivalence.
Here the maximizing law can change with \(n\). The restart
argument is what produces a single law in Theorem~\ref{fixed}.
In fact, under \(I_p<\infty\), convergence in probability to zero
under each fixed \(Q\) also suffices for \eqref{uniform}.
If \(\Lambda_p>0\), the attaining law has
\(\|S_{N_j}\|/t_{N_j}\to\Lambda_p\) almost surely along the
\emph{deterministic} subsequence constructed above. Convergence
in probability to zero would give a further subsequence converging
almost surely to zero, impossible also when \(\Lambda_p=\infty\).

For comparison let \(\cP\) consist of the law of \(X\) alone.
The coordinates are then i.i.d. Write \(Y=\|X\|\), so
\(\E Y^p=I_p<\infty\) and \(b_n=\E\|S_n\|\).
The sequence \(c_n=t_n\) satisfies (4.1)--(4.3) of \cite{EL},
since \(c_n/\sqrt n\uparrow\infty\), \(c_n/c_m\le n/m\)
for \(m\le n\), and \(\sum_n\Prb(Y\ge c_n)\le\E Y^p\).
In their notation \(H(t)=\sup_{\|f\|_{B^*}\le1}
\E[f(X)^2\ind_{\{Y\le t\}}]\). For \(u>0\), \(e^{-v}\le1/v\)
for \(v>0\) gives
\[
 \sum_{n\ge1}\frac1n
 \exp\!\left(-\frac{u^2 c_n^2}{2nH(c_n)}\right)
 \le\frac{2}{u^2}\sum_{n\ge1}\frac{H(c_n)}{n^{2/p}}
 \le\frac{2}{u^2}\E\!\left[Y^2\sum_{n\ge1,\,n\ge Y^p} n^{-2/p}\right]
 \le C_{p,u}\E Y^p .
\]
A zero denominator gives a zero exponential term. The last step
uses \(Y^2\le Y^p\) on \(Y\le1\) and
\(\sum_{n\ge Y^p}n^{-2/p}\le C_p Y^{p-2}\) on \(Y>1\).
Thus \(\alpha_0=0\) in \cite[Theorem~5]{EL}.
Both sides of their (4.4) reduce to
\(\beta_0=\limsup_n b_n/t_n\). Lemma~1 in the cited preprint also gives the
equivalence of the weak law and \(b_n=o(t_n)\) in this case.

Return to an arbitrary family \(\cP\). For comparison with
\cite{LRV}, suppose \(I_{pr}<\infty\). The infimum in
\eqref{threshold} is unchanged if \(S_n^*\) in \eqref{bk}
is replaced by \(\|S_n\|\).
Indeed the upper bound is immediate. For \(0<x<\Lambda_p\),
choose \(a>1\) and \(\eta>0\) with
\((x+\eta)a^{1/p}<\Lambda_p\). Infinitely many \(n\) satisfy
\(b_n>(x+\eta)t_{\lfloor an\rfloor}\). The sequence \(b_k\) is
nondecreasing by conditional Jensen and extendibility. Thus on
\(n\le k\le\lfloor an\rfloor\), the maximizing law at time \(k\)
gives probability at least \(1-u_k(\eta/2)\) to
\(\{\|S_k\|>xt_k\}\). These probabilities tend uniformly to one
on the indicated intervals. Choose disjoint such intervals.
Each contributes at least \(c_{a,r}n^{r-1}\) for large \(n\),
proving divergence. This comparison concerns the infimum only.

\section{Bounded families and weak Haar type}\label{sec:bounded}

Theorem~\ref{fixed} reduces the bounded case to \(b_n=o(t_n)\).
A unit tree initially gives only a bound of order \(t_n\).
Tightness will give the improvement to little \(o\), once we
can charge the steps outside a compact set according to their
frequency.

\subsection{Rare increments}
Set \(F_0(x)=\|x\|\) and
\[
 F_{m+1}(x)=\sup_{\|v\|\le1}
 \tfrac12\big(F_m(x+v)+F_m(x-v)\big).
\]
The two continuations can be optimized separately, so \(F_m(0)=a_m\).
These convex 1-Lipschitz functions satisfy
\(\|x\|\le F_m(x)\le\|x\|+a_m\) and increase with \(m\).
Write \(\Delta_iY_i=Y_i-\E_{i-1}Y_i\) on any filtered probability space.

\begin{lemma}[Sparse increments]\label{sparse}
Let \(1\le p<2\). If \(A_p<\infty\), \(\|Y_i\|\le b\) and \(Y_i\) are adapted, then
\begin{equation}\label{sparseeq}
 \E\norm{\sum_{i=1}^n\Delta_iY_i}
 \le C b\min(m,m^{1/p}),\qquad m=\sum_{i=1}^n\Prb(Y_i\ne0).
\end{equation}
The constant depends only on \(p,A_p\). The hit times need not be predictable.
\end{lemma}
An event \(\{Y_i\ne0\}\) may depend on the current draw.
In \cite[Lemma~3.2]{WeakHaar} selection is predictable.
Here passing directly to the nonzero times could change
conditional centering. We instead charge each step by its
conditional probability of being nonzero.
\begin{proof}
The triangle inequality gives \(2bm\), which suffices for
\(m\le1\) or \(b=0\). For \(m>1\), \(b>0\), use
\(l=\lceil m\rceil\) and \(G=l^{-1}\sum_{j=0}^{l-1}F_j\).
Then \(G\ge\|\cdot\|\), \(G(0)\le a_l\) and
\[
 \tfrac12(G(x+v)+G(x-v))-G(x)
 \le (F_l(x)-F_0(x))/l\le a_l/l\qquad(\|v\|\le1).
\]
For the conditional law \(\mu\) of \(Y_i\) with mean \(\bar y\),
Jensen's inequality and interchange of \(y,y'\) give
\begin{align*}
 \int G\left(x+\frac{y-\bar y}{2b}\right)\mu(\dd y)
 &\le\iint G\left(x+\frac{y-y'}{2b}\right)\mu(\dd y)\mu(\dd y')\\
 &\le G(x)+2(a_l/l)\mu(y\ne0).
\end{align*}
The difference divided by \(2b\) is in the unit ball, and the
conditional probability that at least one draw is nonzero is at
most \(2\mu(y\ne0)\). Iterate with
\(x\) the previous centered sum divided by \(2b\). The resulting bound
\(2b a_l(1+2m/l)\) is at most \(6b A_p(2m)^{1/p}\),
since \(m\le l\le2m\).
\end{proof}

\begin{lemma}[Tight approximation]\label{bounded}
Let \(1\le p<2\) and \(A_p<\infty\). Fix a uniformly tight
family of laws supported in a ball of radius \(R\) about zero.
For adapted sequences \(X_i\) with conditional laws in this family,
\[
 \E\norm{\sum_{i\le n}\Delta_i X_i}=o(t_n)
\]
uniformly over all such sequences. No centering of the original
laws is required.
\end{lemma}
\begin{proof}
By uniform tightness choose a compact set
\(K\) inside the ball with \(\sup_\mu\mu(K^c)\le\rho\). On \(K\)
map \(x\) to the first covering point in a finite \(\delta\)-net
in \(K\), and put \(f=0\) elsewhere. This is a Borel map.
Apply \(\Delta_i\) to each term in
\[
 X_i=f(X_i)+(X_i-f(X_i))\ind_K(X_i)+X_i\ind_{K^c}(X_i).
\]
The centered sum of the first terms has expected norm at most
\(C_{K,\delta}\sqrt n\), by Euclidean martingale orthogonality and
equivalence of norms on a fixed finite-dimensional space. The other
terms satisfy Lemma~\ref{sparse} with bounds \(\delta,R\)
and expected counts at most \(n,n\rho\), respectively. Uniformly
in the law,
\begin{equation}\label{tight}
 t_n^{-1}\E\norm{\sum_{i\le n}\Delta_i X_i}
 \le C_{K,\delta}n^{1/2-1/p}+C\delta+CR\rho^{1/p}.
\end{equation}
First let \(n\to\infty\), then \(\rho,\delta\downarrow0\).
\end{proof}

\subsection{From finite trees to a compact family}
For \(v\in B\) write \(\nu_v=(\delta_v+\delta_{-v})/2\).

\begin{lemma}\label{witness}
Let \(1<p_j<2\) with \(A_{p_j}=\infty\) for every \(j\).
There exist a countable compact family \(\cP_0\) of laws
\(\nu_v\) with common compact support, one feedback law and
deterministic times \(N_j\uparrow\infty\) such that
\[
 \|S_{N_j}\|\ge j N_j^{1/p_j}\quad\text{eventually almost surely}.
\]
\end{lemma}
\begin{proof}
Set \(N_0=0\). Choose \(n_j\ge j(1+N_{j-1})\) so large that
\[
 a_{n_j}\ge 6j^2 n_j^{1/p_j},\qquad
 N_{j-1}\le j n_j^{1/p_j},\qquad N_j=N_{j-1}+n_j .
\]
Such lengths exist arbitrarily far out since \(A_{p_j}=\infty\).
Set \(\eta_j=j^2 n_j^{1/p_j}/n_j\). With \(m\) steps remaining,
at each reachable state \(x\) choose one \(v\) of norm at most one
such that
\[
 \tfrac12\big(F_{m-1}(x+v)+F_{m-1}(x-v)\big)
 \ge F_m(x)-\eta_j .
\]
Use the same choice for identical states at that time. Summing
the conditional inequalities bounds the total loss by \(n_j\eta_j\),
so the expected terminal norm is at least \(5j^2 n_j^{1/p_j}\).
Let \(V_j\) be the finite set of directions used. Put
\[
 K_0=\{0\}\cup\bigcup_{j\ge1}j^{-1}V_j,\qquad
 \cP_0=\{\nu_v:v\in K_0\}.
\]
The sets shrink to zero, so \(K_0\) is compact. The laws are
carried by \(K_0\cup(-K_0)\). The tree scaled by \(1/j\) is
admissible for \(\cP_0\), since its decisions depend only on time
and the observed sum multiplied by \(j\), even at a zero step.
The map from directions to their symmetric laws is weakly continuous. Hence
\(b_{n_j}(\cP_0)\ge 5j n_j^{1/p_j}\).

Restart maximizing policies for \(\cP_0\) on these blocks.
By \eqref{comparison} and Azuma's inequality for \(-L_{n_j}\),
the probability of a displacement below \(4j n_j^{1/p_j}\)
is at most \(\exp(-j^2 n_j^{2/p_j-1}/8)\). These probabilities
are summable since \(2/p_j-1>0\). By Borel--Cantelli, eventually
the displacement has norm at least \(4j n_j^{1/p_j}\).
The previous sum has norm at most \(N_{j-1}\le j n_j^{1/p_j}\)
and \(N_j\le2n_j\), giving the stated bound.
\end{proof}

\subsection{Identification of the geometry}\label{sec:geo}
The following consequences of \cite[Theorem~1.1 and Corollary~1.2]{WeakHaar}
are included with a direct proof from the sparse estimate. We need only
the square-sum bound and types strictly below \(p\).

\begin{proposition}\label{geo}
For \(1<p<2\), \(A_p<\infty\) is equivalent to \eqref{weak}.
In this case \eqref{weak} holds on arbitrary filtrations and \(B\)
has martingale type \(s\) for every \(1<s<p\).
\end{proposition}
\begin{proof}
On unit dyadic trees \eqref{weak} gives \(a_n\le C n^{1/p}\).
Conversely assume \(A_p<\infty\). Take \(s=2\) or \(1<s<p\),
and normalize the differences by \(\sum_{i=1}^n\E\|d_i\|^s=1\).
A zero sum of moments gives only zero differences almost surely.
Put \(m(t)=\sum_i\Prb(\|d_i\|>t)\le\min(n,t^{-s})\) for \(t>0\).
Integrate \eqref{sparseeq} for
\(Y_i(t)=\ind_{\{\|d_i\|>t\}}d_i/\|d_i\|\), zero at \(d_i=0\).
Indeed \(\int_0^\infty Y_i(t)\dd t=d_i\) in \(L^1(B)\), so
conditional centering commutes with this integral. Thus
\[
 \E\norm{\sum_i d_i}
 \le C\int_0^\infty\min\{m(t),m(t)^{1/p}\}\dd t
 \le C_{p,s,A_p}
 \begin{cases}
 n^{1/p-1/2},&s=2,\\
 1,&1<s<p.
 \end{cases}
\]
For \(s=2\) integrate \(\min(n^{1/p},t^{-2/p})\), splitting at
\(n^{-1/2}\). For \(s<p\) integrate \(t^{-s/p}\) up to 1 and
\(t^{-s}\) thereafter. Call the resulting bound \(K\), taking the
constant large enough that \(K\ge1\). By homogeneity the first-moment
bound is \(K(\sum_i\E\|d_i\|^s)^{1/s}\) for every sequence of length
at most \(n\). The constant is uniform over filtered probability
spaces, so the same bound applies under the conditional probabilities below.

For the good-\(\lambda\) step \cite{Burkholder1973}, write \(M_k=\sum_{i\le k}d_i\), \(M^*=\max_k\|M_k\|\),
\(D^*=\max_i\|d_i\|\) and \(V_i^s=\sum_{j\le i}\E_{j-1}\|d_j\|^s\).
Fix \(\rho=3^{-s}/2\) and let \(\tau\) be the first time
\(\|M_k\|>\lambda\), where \(\lambda>0\).
Conditionally on \(\{\tau=k\}\) of positive probability,
\(d_i\ind_{\{KV_i\le\rho\lambda\}}\), \(i>k\), remain martingale
differences since \(\{\tau=k\}\in\F_k\) and \(V_i\) is
\(\F_{i-1}\)-measurable. Under this conditional probability
their \(s\)-moments sum to the conditional expectation of
\[
 \sum_{i>k}\ind_{\{KV_i\le\rho\lambda\}}(V_i^s-V_{i-1}^s)
 \le(\rho\lambda/K)^s .
\]
Indeed, the indices kept after \(k\) form an initial segment.
By the first-moment bound and Doob's weak maximal inequality, their
partial sums exceed \(\lambda\) in norm with conditional probability
at most \(\rho\). On \(D^*\le\lambda\) we have
\(\|M_\tau\|\le2\lambda\) at a crossing, and \(KV_n\le\rho\lambda\)
retains all later terms. Summing over \(k\) gives
\[
 \Prb(M^*>3\lambda)\le
 \Prb(D^*>\lambda)+\Prb(KV_n>\rho\lambda)+\rho\Prb(M^*>\lambda).
\]
Integrate against \(s\lambda^{s-1}\dd\lambda\).
Since \(M^*\le\sum_i\|d_i\|\in L^s\), we can collect the terms
in \(\E(M^*)^s\) on the left with coefficient \(3^{-s}-\rho=\rho\).
Use \((D^*)^s\le\sum_i\|d_i\|^s\) and
\(\E V_n^s=\sum_i\E\|d_i\|^s\) to obtain
\[
 \rho\E(M^*)^s\le
 \big(1+(K/\rho)^s\big)\sum_i\E\|d_i\|^s .
\]
This gives both assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}\textup{(i)}]
For bounded families tightness follows from weak compactness.
When \(A_p<\infty\), Lemma~\ref{bounded} gives \(b_n=o(t_n)\)
and Theorem~\ref{fixed} applies. Conversely, if \(A_p=\infty\),
take \(p_j=p\) in Lemma~\ref{witness}. Proposition~\ref{geo}
identifies the condition with weak Haar type.
\end{proof}

If \(\mt(B)<2\), a single compact family and one feedback law
witness failure simultaneously for every \(\mt(B)<p<2\).
Indeed choose \(p_j\downarrow\mt(B)\) strictly from above.
Proposition~\ref{geo} forces \(A_{p_j}=\infty\) for each \(j\).
On the one event of Lemma~\ref{witness}, for each such \(p\)
we eventually have
\(\|S_{N_j}\|/N_j^{1/p}\ge j\) since \(p_j<p\).
At \(p=1\), \(a_n\le n\) always holds. Tightness still matters.
In \(\ell_1\), choosing \(\nu_{e_i}\) at time \(i\) gives
\(\|S_n\|=n\) on every path. For more general examples without
tightness see \cite[Lemma~3.44 and Theorem~3.45]{Pnotes}.

\begin{corollary}\label{auto}
Let \(1\le p<2\), \(r>1\). All families with \(I_{pr}<\infty\)
have \(K_{p,r}(x)<\infty\) for every \(x>0\) if and only if
\(A_p<\infty\).
\end{corollary}
\begin{proof}
For \(p>1\), necessity follows by testing bounded families and
using Theorem~\ref{main}\textup{(i)}. For \(p=1\) we have
\(A_1\le1\) in every space. Conversely
assume \(A_p<\infty\), put \(s=pr\) and \(M=I_s\).
For the part of norm at most \(2^J\), centered conditionally,
use Lemma~\ref{bounded}. Truncation to zero preserves tightness.
For \(2^h<\|X_i\|\le2^{h+1}\), the expected count is at most
\(nM2^{-hs}\). After division by \(t_n\), \eqref{sparseeq} bounds
the remaining contribution by
\(CM^{1/p}\sum_{h\ge J}2^{h(1-s/p)}\to0\).
The decomposition into these size classes holds in \(L^1(B)\)
for each fixed \(n\), by integrability and continuity of conditional
centering on \(L^1\). First let \(n\) and then \(J\) tend to infinity.
Apply \eqref{allthresholds}.
\end{proof}

\section{A common law for the radii}\label{sec:radii}

The last geometric series ceases to decay at \(s=p\).
Summing separate bounds for the size classes then loses the
information that all the sizes come from a single tail envelope.
We retain this information by integrating the choice of direction
against one radius law.

\begin{lemma}\label{domrad}
Let \((Y_i)_{i=1}^n\) be adapted to a filtration \((\F_i)_{i=0}^n\).
Suppose that \eqref{rad} holds with constant \(C\) and that, for each
\(i\) and each \(t>0\), \(\Prb(\|Y_i\|>t\mid\F_{i-1})\le\Prb(D>t)\)
almost surely, where \(D\ge0\) belongs to \(L^p\). Then
\[
 \E\norm{\sum_{i\le n}\Delta_iY_i}\le2C n^{1/p}\|D\|_p .
\]
\end{lemma}
\begin{proof}
For a nonnegative \(R\in L^p\) set \(J_0(x)=\|x\|\) and
\[
 \Psi_m(x,t)=\sup_{\|v\|\le1}
 \frac{J_m(x+tv)+J_m(x-tv)}{2},\qquad
 J_{m+1}(x)=\E\Psi_m(x,R).
\]
The functions \(J_m\) are convex and 1-Lipschitz. As a function of
\(t\), \(\Psi_m\) is even, convex, 1-Lipschitz and increasing on
\([0,\infty)\) in the nonstrict sense. For finite-valued \(R\),
near optimization at each node gives \(J_n(0)\le Cn^{1/p}\|R\|_p\).
Indeed, choosing within \(\eta\) of each supremum after observing
the radius loses at most \(n\eta\) in total. Let \(\eta\downarrow0\).
For two coupled radii \(R,R'\) the recursions differ uniformly at step
\(n\) by at most \(n\E|R-R'|\), by induction. Finite-valued approximation
in \(L^p\) gives the bound for general \(R\).

As \(B\) is Polish, take a regular conditional law of \(Y_i\)
given \(\F_{i-1}\). Intersect the full-measure sets for positive
rational thresholds and use right continuity down to \(t=0\).
In particular \(Y_i\) is integrable. Take \(R=2D\). For such a
conditional law \(\mu\) with mean \(\bar y\),
\begin{align*}
 \int J_m(x+y-\bar y)\,\mu(\dd y)
 &\le\iint J_m(x+y-y')\,\mu(\dd y)\mu(\dd y')\\*
 &\le\iint\Psi_m(x,\|y\|+\|y'\|)\,\mu(\dd y)\mu(\dd y')\\*
 &\le\int\Psi_m(x,2\|y\|)\,\mu(\dd y)\le J_{m+1}(x).
\end{align*}
The first step is Jensen's inequality in \(y'\). For the second,
average the integrand with its transpose and use the direction
\((y-y')/(\|y\|+\|y'\|)\), taken as zero for a zero denominator.
The third step uses convexity at the midpoint of \(2\|y\|\)
and \(2\|y'\|\). The last uses monotonicity and the common
stochastic bound. Apply the inequality at the previous centered
sum with \(m=n-i\) and iterate to bound the left side of the
lemma by \(J_n(0)\le2Cn^{1/p}\|D\|_p\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}\textup{(ii)}]
Suppose \eqref{rad} holds. Taking \(R_i=1\) gives \(A_p<\infty\).
Set \(Y_i=X_i\ind_{\{\|X_i\|>L\}}\). Since the laws are centered,
\(X_i=\Delta_i(X_i-Y_i)+\Delta_iY_i\).
Truncating to zero preserves uniform tightness, so
Lemma~\ref{bounded} makes the contribution of the first term
\(o(t_n)\) uniformly. Before centering, the conditional norm
tails of \(Y_i\) are bounded by those of
\(D=W\ind_{\{W>L\}}\), with \(W\) from Section~\ref{sec:kernels}.
Lemma~\ref{domrad} applied to the sum of \(\Delta_iY_i\) gives
\[
 \limsup_n b_n/t_n\le 2C\big(\E W^p\ind_{\{W>L\}}\big)^{1/p}.
\]
Let \(L\to\infty\) and use Theorem~\ref{fixed}.

If \eqref{rad} fails, normalize the \(j\)-th violating tree to have
\(\E[(R^{(j)})^p]=1\) and choose its expected norm at least
\(j2^j t_{n_j}\). The triangle inequality and \(\E R^{(j)}\le1\)
give \(n_j^{1-1/p}\ge j2^j\), so \(n_j\to\infty\).
Scale the increments by \(2^{-j}\).
At each positive-probability history of the observed increments
take the actual conditional law of the next increment, including
the first marginal at the empty history. Call this finite set
\(C_j\). Each such law is a mixture of the node laws given
the full labelled past \((R_{<i},\eps_{<i})\), before the new
radius is revealed. Each node law is symmetric and has norm tail
dominated by the tail of \(2^{-j}R^{(j)}\), since the sign is
still fresh when the direction is selected. Both properties
pass to the mixtures, and all supports are finite. We include
the actual mixtures in \(C_j\) by construction, so no convexity
assumption on the family of laws is needed.

Consequently \(\cP=\{\delta_0\}\cup\bigcup_j C_j\) is countable
and weakly compact. Indeed the members of \(C_j\) have \(p\)-th
moments at most \(2^{-jp}\), so they converge uniformly to
\(\delta_0\) as \(j\to\infty\), by Markov's inequality.
For each level \(j\) a single tail dominates every member of
\(C_j\), so integration of their levelwise sum gives
\(I_p\le\sum_j 2^{-jp}<\infty\), independently of the numbers of
nodes. Use \(\delta_0\) at histories of probability zero and
after the horizon. By induction on the observed history, the
resulting kernels reproduce the joint increment law of the scaled
test. Hence \(b_{n_j}\ge 2^{-j}j2^j t_{n_j}=j t_{n_j}\).
Theorem~\ref{fixed} gives one law with infinite normalized limsup.
\end{proof}

\begin{proof}[The index assertion in Theorem~\ref{main}]
Martingale type \(p\) implies \eqref{rad} by \eqref{mt} applied
to the filtration of the pairs \((R_i,\eps_i)\). If either universal strong law holds at
\(1<p<2\), then \(A_p<\infty\), hence every martingale type below
\(p\) holds by Proposition~\ref{geo}. Conversely, if \(1<p<\mt(B)\),
choose a martingale type \(s>p\). Then \(a_n\le Cn^{1/s}\). Applying
Proposition~\ref{geo} at an intermediate exponent then gives
martingale type \(p\). Thus the two suprema are \(\mt(B)\).
At \(p=1\), \(I_1<\infty\) suffices in every space by the bounded
approximation above with the tail bounded by
\(2n\E[W\ind_{\{W>L\}}]\) before normalization. Nontrivial
martingale type is equivalent to superreflexivity \cite{Pis}.
\end{proof}

\subsection{An equivalent conditional tail bound}\label{sec:tailcomparison}

We compare the radius test with the finite trees of
\cite{CommonTails}. A finite centered tree \(\mathcal T\) of
depth \(n\ge1\) has finitely many labelled outgoing edges at each
nonterminal node \(v\). Their probabilities are positive and the
mean of their increments in \(B\) is zero. Retain the labels even
when increments coincide, and pad shorter branches by zeros. Write
\(\Prb_v\) for the law of the next edge at \(v\), \(d\) for its
increment, \(d_i\) for the successive increments and \(S_n=\sum_i d_i\).
For \(1<s\le2\) set
\begin{equation}\label{treetail}
 g_{\mathcal T}(t)=\max_v\Prb_v(\|d\|>t),\qquad
 e_s(\mathcal T)=s\int_0^\infty t^{s-1}g_{\mathcal T}(t)\dd t .
\end{equation}
The maximum is over all nonterminal nodes, at all times. Define
\begin{equation}\label{treeconstants}
 H_s(B)=\sup_{\mathcal T}\frac{\E\|S_n\|}{(n e_s(\mathcal T))^{1/s}},
\end{equation}
where the supremum runs over all depths and the ratio is zero
at zero cost. For \(1<s<2\) let \(\Rad_s(B)\) be the best
constant in the radius test at exponent \(s\).
\begin{proposition}\label{radiuscomparison}
For \(1<p<2\),
\begin{equation}\label{tailcomparison}
 \Rad_p(B)\le H_p(B)\le 2\Rad_p(B).
\end{equation}
Both inequalities hold at each fixed depth.
\end{proposition}
\begin{proof}
At each step of \eqref{rad} use the pair \((R_i,\eps_i)\) as the
label of a \emph{single} edge. Give the edge \((r,\sigma)\),
\(\sigma=\pm1\), probability \(\Prb(R_1=r)/2\), omitting
zero-mass radii. At the parent the past is fixed. For each
possible radius the strategy specifies a direction, and
averaging over the sign gives zero. Since the norm of the increment
is at most \(R_i\), every node tail is bounded by the tail of \(R_1\).
Thus \(e_p(\mathcal T)\le\E R_1^p\), proving the first inequality.
Keeping the radius and the sign on the same edge ensures that the
tail at the parent is computed before the radius is known.

Conversely, for a finite centered tree the maximum in \eqref{treetail}
is a nonincreasing right-continuous step function on \([0,\infty)\)
with finitely many jumps, eventually zero. It is the tail of a
nonnegative finite-valued variable \(D_0\), with mass
\(1-g_{\mathcal T}(0)\) at zero and
\(\E D_0^p=e_p(\mathcal T)\). Use the filtration of the edge labels.
Then \(\Delta_i d_i=d_i\), and every conditional tail of \(\|d_i\|\)
is dominated by that of \(D_0\). If \(e_p(\mathcal T)=0\),
all increments vanish on every path of positive probability.
For positive cost, write \(C_n\) for the best radius constant at
depth \(n\), finite by the triangle inequality. The proof of
Lemma~\ref{domrad} uses only the \(n\)-step test with independent
copies of \(2D_0\). Hence
\[
 \E\|S_n\|\le 2C_n(n e_p(\mathcal T))^{1/p}.
\]
This proves the second inequality at depth \(n\). Taking suprema
over \(n\) proves the assertion also for extended constants.
\end{proof}

\section{Two strict separations at the same exponent}\label{sec:separation}

One obstruction to \eqref{rad} can already be seen without
feedback. By Theorem~\ref{main}\textup{(ii)}, applied to singleton
families, \eqref{rad} implies the classical strong law at scale
\(t_n\) for every centered i.i.d.\ sequence with a finite
\(p\)-moment. By de Acosta's characterization \cite{deA,LLR},
\(B\) must have Rademacher type \(p\). See also
\cite[Proposition~5.1]{CommonTails} for the common-tail formulation.
We construct a space in which all bounded families pass the
strong law but even this independent test can fail.

\begin{proposition}\label{lat}
For every \(1<p<2\) there is a separable reflexive space \(B_+\) of
weak Haar type \(p\) without Rademacher type \(p\).
\end{proposition}
Haar type \(p\) applied to deterministic directions would give
Rademacher type \(p\). Thus the example answers Problem~1 in
\cite{Wen}. The symmetric recursion
is in the spirit of Tzafriri's construction \cite{Tz}. See also the
distinction between symmetric and ordered variants in \cite{DKSS}.

\begin{proof}
Let \(q=p/(p-1)\), \(u=q/2>1\), \(u'=u/(u-1)\) and \(0<\theta<1\).
On finitely supported real sequences put \(Z_0(x)=\|x\|_\infty\) and
\begin{equation}\label{rec}
 Z_{h+1}(x)=\max\left\{\|x\|_\infty,\,
 \theta\sup_{k,E_1,\ldots,E_k}k^{-1/u'}\sum_{\ell=1}^k Z_h(E_\ell x)\right\}.
\end{equation}
Here \(k\ge1\) and the \(E_\ell\) are disjoint finite coordinate
sets, possibly empty, also denoting projections. The norms are
symmetric, unconditional and monotone in coordinate magnitudes.
By induction and H\"older, \(Z_h\uparrow Z\le\|\cdot\|_u\).
For each fixed partition the sum has finitely many terms.
Passing to the limit in it and commuting the suprema over
depth and partitions gives the same recursion for \(Z\). Moreover,
\begin{equation}\label{depth}
 0\le Z(x)-Z_h(x)\le\theta^{h+1}\|x\|_u.
\end{equation}
For \(h=0\) use the limit equation, then insert the preceding error in
\eqref{rec} and use \(k^{-1/u'}\sum_\ell\|E_\ell x\|_u\le\|x\|_u\).

The order in the next argument is to fix the recursion depth,
construct vectors with arbitrarily small norm at that depth,
and only then use the uniform error bound \eqref{depth}.
We claim \(\inf_{\|x\|_u=1} Z_h(x)=0\) for every \(h\). For \(h=0\)
use long constant vectors. Assuming the claim at \(h\), fix \(m\)
and start with \(K_0=1\). Choose successively disjoint nonnegative
vectors \(x_j\) and increasing integers \(K_j\) with
\[
 \|x_j\|_u=1,\quad Z_h(x_j)\le 2^{-j}K_{j-1}^{-1/u},\quad
 K_j^{-1/u'}\norm{\sum_{i\le j}x_i}_1\le1
 \quad(1\le j\le m).
\]
For \(x=\sum_{j\le m}x_j\) and \(K_{j-1}\le k\le K_j\), the
contribution to the normalized sum in \eqref{rec} of \(i<j\) is at
most \(k^{-1/u'}\|\sum_{i<j}x_i\|_1\le1\). The \(j\)-th is at most
1 by H\"older. For \(i>j\), monotonicity gives
\(Z_h(E_\ell x_i)\le Z_h(x_i)\) and \(k\le K_{i-1}\).
The total remaining cost is therefore at most
\(k^{1/u}\sum_{i>j}Z_h(x_i)\le\sum_{i>j}2^{-i}\le1\).
For \(k>K_m\) use the first estimate on all vectors.
\(Z_{h+1}(x)\le3\) while \(\|x\|_u=m^{1/u}\). By induction and
\eqref{depth},
\begin{equation}\label{inf}
 \inf\{Z(x):x\in c_{00},\ \|x\|_u=1\}=0 .
\end{equation}

In dimension \(m\) define \(\|y\|_{Y_m}^2=Z(|y|^2)\), with squares
taken coordinatewise, and put
\[
 W_m=\{w\ge0:\langle w,x\rangle\le Z(x)\text{ for all } x\ge0\}.
\]
By finite-dimensional duality and unconditionality,
\(Z(x)=\max_{w\in W_m}\langle w,|x|\rangle\). Thus the proposed norm
is a supremum of weighted Euclidean seminorms and separates points.
For \(w_1,\ldots,w_n\in W_m\) we have
\begin{equation}\label{weights}
 \langle\max_{k\le n}w_k,x\rangle\le\theta^{-1}n^{1/u'}Z(x)\quad(x\ge0).
\end{equation}
Assign each coordinate to the first maximizing \(k\). The left side is
at most \(\sum_k Z(E_kx)\), so the limit recursion applies.

For a \(Y_m\)-valued dyadic martingale \(F_0,\ldots,F_n\), let
\(d_k=F_k-F_{k-1}\). Its coordinate squares \(|d_k|^2\) are predictable.
Choose predictable norming \(w_k\in W_m\) node by node, and set
\(b_k=\max_{j\le k}w_j\) coordinatewise. Since \(b_k\) is
predictable, the cross term in the pairing with
\(|F_{k-1}+d_k|^2\) has conditional expectation zero. Thus
\begin{align*}
 \sum_k\E\|d_k\|_{Y_m}^2
 &\le\sum_k\E\langle b_k,|F_k|^2-|F_{k-1}|^2\rangle\\
 &\le\E\langle b_n,|F_n|^2\rangle
 \le\theta^{-1}n^{1/u'}\E\|F_n\|_{Y_m}^2 .
\end{align*}
Indeed, summation by parts subtracts
\(\langle b_1,|F_0|^2\rangle\) and
\(\sum_{k<n}\langle b_{k+1}-b_k,|F_k|^2\rangle\)
from the terminal pairing. Both are nonnegative.

Put \(B_m=Y_m^*\). Pair a sum of \(B_m\)-valued dyadic differences
\(e_k\) with an arbitrary terminal \(Y_m\)-valued \(F\), taking
\(F_k=\E_k F\). Orthogonality and Cauchy--Schwarz give
\[
 \left|\E\left\langle\sum_ke_k,F\right\rangle\right|
 =\left|\sum_k\E\langle e_k,d_k\rangle\right|
 \le\theta^{-1/2} n^{1/p-1/2}
 \left(\sum_k\E\|e_k\|_{B_m}^2\right)^{1/2}\|F\|_{L^2(Y_m)}
\]
since \(1/(2u')=1/p-1/2\). Dualize on the finite dyadic
probability space and sum the squared estimates over the first
\(M\) components. Monotone convergence as \(M\to\infty\) gives
\eqref{weak} for \(B_+=(\bigoplus_m B_m)_{\ell_2}\).

If \(B_+\) had Rademacher type \(p\), the normalized unconditional
coordinate bases would give \(\|a\|_{B_m}\le C\|a\|_p\) uniformly.
Duality gives \(\|y\|_q\le C\|y\|_{Y_m}\). Apply this to
\(y_i=\sqrt{|x_i|}\). Since \(q=2u\), squaring gives
\(\|x\|_u\le C^2 Z(x)\), contrary to \eqref{inf}. The Hilbertian
sum of finite-dimensional spaces is separable and reflexive.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{endpoint}]
Take \(Y=B_+\). The preceding argument excludes \eqref{rad}
on \(Y\). The necessity proof of Theorem~\ref{main}\textup{(ii)}
therefore gives a countable family of symmetric finite laws
with \(I_p<\infty\) and \(\Lambda_p=\infty\).

For \(X\) use Theorem~\ref{treesep} in Appendix~\ref{sec:tree}.
Its construction separates a common radius law from deterministic
sizes that vary with the time. It violates even the first-moment
consequence of martingale type \(p\) on dyadic differences.
Both \(X\) and \(Y\) have \(A_p<\infty\), hence all martingale
types below \(p\) by Proposition~\ref{geo}. Neither has type \(p\)
in the martingale sense. A larger martingale type \(s\) would give
\(a_n=O(n^{1/s})\) and hence martingale type \(p\) by the same
proposition at an intermediate exponent. This proves the index
assertions.
\end{proof}

In particular \(H_p(X)<\infty\) by Proposition~\ref{radiuscomparison}.
If \(H_s(X)<\infty\) for some \(p<s\le2\), unit dyadic trees would
again give \(a_n=O(n^{1/s})\). Thus the common-tail estimate holds
at its critical exponent \(p\) on \(X\), yet martingale type \(p\)
fails. This answers \cite[Question~5.9]{CommonTails} negatively.

\section{The effect of choosing the laws in advance}\label{sec:ind}

A fixed plan below means a sequence of laws chosen in advance,
with independent draws. We return to the three-step example by
asking whether its advantage for feedback persists at scale \(t_n\).
First we compare the attainable constants. We then give a family
for which feedback changes whether the strong law holds at all.

\subsection{An exact upper limit on coordinate axes}\label{sec:axes}
In \(\ell_1\) write \(e_j\) for the unit vectors. For \(1<p<2\)
put \(a=1-1/p\), \(w_j=j^{-a}\) and
\[
 \cP_{\rm ax}=\{\delta_0\}\cup\{\nu_{w_j e_j}:j\ge1\},\qquad
 \cP_{\rm line}=\{\delta_0\}\cup\{\nu_{w_j e_1}:j\ge1\}.
\]
Each family is weakly compact, and a single compact set carries
both since \(w_j\to0\). Their sets of one-step norm laws coincide.
For \(\cP_{\rm line}\), scalar orthogonality gives \(b_n\le\sqrt n\)
and hence \(\Lambda_p=0\). For \(\cP_{\rm ax}\) even the fixed
plan using axis \(j\) at time \(j\) has
\(t_n^{-1}\sum_{j\le n}w_j\to p\) on every path.
The following result computes the feedback optimum and gives a
strict upper bound for all fixed plans.

\Needspace{11\baselineskip}
\begin{proposition}\label{axes}
Set
\[
 D_a=\sum_{k\ge1}(2k-1)^{1-1/a},\qquad \theta=D_a^a .
\]
For \(\cP_{\rm ax}\), \(b_n/t_n\to p\theta\). This is the
attainable almost sure upper limit in Theorem~\ref{fixed} and
the threshold in \eqref{threshold} for every \(r\ge1\). The
series diverges at the threshold. Under each independent product
of laws from \(\cP_{\rm ax}\),
\[
 \limsup_{n\to\infty}\|S_n\|/t_n\le p\theta-\theta |J|/4
 \quad\text{almost surely},\qquad
 J=\left[(2/(9\theta))^{1/a},(2/(7\theta))^{1/a}\right].
\]
\end{proposition}

\begin{proof}
Let \(Z_j=(S_n)_j/w_j\) be the signed count on axis \(j\).
At each time its increment, conditional on the observed past, is
either zero or a fair sign. Thus cross terms at distinct times have
expectation zero. Summing the second moments by Tonelli gives
\(\sum_j\E Z_j^2=\sum_{i\le n}\Prb(X_i\ne0)\le n\).
The counts are integers, so we can retain the integer constraint
in the following optimization.
For \(x,c>0\) set
\[
 h_c(x)=\max_{m\in\{0,1,\ldots\}}(x^{-a}m-cm^2),\qquad
 m_c(x)=\left\lfloor\frac{x^{-a}/c+1}{2}\right\rfloor .
\]
The latter is the largest maximizer, and \(m_c(x)\ge k\)
exactly when \(x\le[c(2k-1)]^{-1/a}\). Since \(0<a<1/2\),
\(D_a<\infty\). Summing the layers with weights \(2k-1\)
and 1, respectively, gives
\begin{equation}\label{integrals}
 \int_0^\infty m_c(x)^2\dd x=D_a c^{-1/a},\qquad
 \int_0^\infty x^{-a}m_c(x)\dd x=pD_a c^{1-1/a}.
\end{equation}
All three functions \(m_c^2\), \(x^{-a}m_c\) and \(h_c\) are
nonnegative and nonincreasing. They vanish for \(x>c^{-1/a}\)
and are \(O_c(x^{-2a})\) near zero. For each of these functions
\(f\), comparison on successive mesh intervals gives
\[
 \int_{1/n}^\infty f(x)\dd x
 \le n^{-1}\sum_{j\ge1}f(j/n)
 \le\int_0^\infty f(x)\dd x .
\]
At \(c=\theta\) the two integrals in \eqref{integrals} are
\(1\) and \(p\theta\), respectively. Thus \(\int_0^\infty
h_\theta(x)\dd x=(p-1)\theta\). Apply the defining inequality
for \(h_\theta(j/n)\) at the integer \(|Z_j|\) and use
\(\sum_j\E Z_j^2\le n\) to get, uniformly over all policies,
\begin{equation}\label{budget}
 \frac{\E\|S_n\|}{t_n}
 =\frac1n\sum_{j\ge1}(j/n)^{-a}\E|Z_j|
 \le\theta+\frac1n\sum_{j\ge1}h_\theta(j/n)\ \longrightarrow\ p\theta .
\end{equation}

\shead{Attainment in expectation}
Fix \(c>\theta\) and take the finitely many positive targets
\(m_j=m_c(j/n)\). Use each axis in turn until its signed count
first reaches \(\pm m_j\). Stop at time \(n\), using zeros if
all targets have already been reached. The current axis and count
are functions of the observed steps. One can realize this rule
using independent stacks of fair signs, one stack per axis.
The next unused sign is fair given the observations, so this
realization has the stipulated conditional laws. The time needed
without the horizon cutoff is consequently a sum of independent
exit times \(\tau_{m_j}\) of simple symmetric walks started at zero.

For the walk \(W_l\) started at an integer \(|z|<m\), let
\(\tau_m\) be the first hit of \(\{-m,m\}\). Optional stopping gives
\[
 \E_z(\tau_m\wedge l)=\E_z W_{\tau_m\wedge l}^2-z^2\le m^2-z^2 .
\]
Monotone convergence first gives integrability. Bounded convergence
on the right then gives \(\E_z\tau_m=m^2-z^2\).
The mean bound is uniform in \(z\), so the Markov property at
multiples of \(2m^2\) and Markov's inequality give
\(\Prb_z(\tau_m>2km^2)\le2^{-k}\).
In particular \(\E_0\tau_m^b\le C_bm^{2b}\) for \(b=2,4\).

By \eqref{integrals} the total mean divided by \(n\) tends to
\(D_a c^{-1/a}<1\). The variance is bounded by
\(C\max_j m_j^2\sum_j m_j^2=O(n^{1+2a})=o(n^2)\).
Thus all targets are reached with probability tending to one.
On this event the normalized reward is
\(n^{-1}\sum_j(j/n)^{-a}m_j\to pD_a c^{1-1/a}\).
Let \(c\downarrow\theta\). Together with \eqref{budget} this
proves the limit. Theorem~\ref{fixed} applies at every \(r\).

\shead{The boundary}
Now take \(m_j=m_\theta(j/n)\). On completion the norm is
\(n^{-a}\sum_j(j/n)^{-a}m_j\). The right sums are bounded
above by the integrals, so \(\sum_jm_j^2\le n\). For the reward
the deficit satisfies
\[
 0\le np\theta-\sum_j(j/n)^{-a}m_j
 \le n\int_0^{1/n} x^{-a}m_\theta(x)\dd x\le C n^{2a}.
\]
For \(j/n\in J\), \(m_j=2\) and
\(7\theta/2\le(j/n)^{-a}\le9\theta/2\).
Choose \(C'>2C/(7\theta)\) and raise \(K_n=\lceil C'n^{2a}\rceil\)
of these targets to 3. This is possible since \(K_n=o(n)\) and
there are \(n|J|+O(1)\) eligible indices.
The weighted sum increases by at least \(7\theta K_n/2\),
so the terminal norm on completion is strictly above \(p\theta t_n\).
The mean time increases by \(5K_n\), giving a total mean of at most
\(n+C''n^{2a}\).

We show that the probability of finishing by \(n\) stays bounded
away from zero. For a walk started at zero, uniformly for
integers \(m\ge2\), \(\Prb_0(\tau_m\le m^2/2)\ge c_0>0\). Indeed, with
\(k_m=\lfloor m^2/2\rfloor\) we have \(m/\sqrt{k_m}\to\sqrt2\).
The central limit theorem gives
\[
 \Prb_0(\tau_m\le k_m)\ge\Prb_0(W_{k_m}\ge m)
 \longrightarrow 1-\Phi(\sqrt2)>0 ,
\]
where \(\Phi\) is the standard normal distribution function.
For each of the finitely many remaining \(m\ge2\), the first
\(m\) signs are all positive with probability \(2^{-m}\) and
\(k_m\ge m\).
For each fixed \(j\), eventually \(j/n\notin J\), so its target is
unchanged and \(m_j^2/n^{2a}\to j^{-2a}/(4\theta^2)\).
Since \(\sum_j j^{-2a}\) diverges, choose a fixed \(L\) so that
half the sum of the first \(L\) limits is strictly greater
than \(C''\). For all large \(n\) these targets are at least 2,
and saving half their combined mean saves more than \(C''n^{2a}\)
steps. With probability at least \(c_0^L\) all of these walks
finish within half their respective means.

For the other positive targets, including the raised ones, write
\(Y_j\) for each time minus its mean and let \(U=\sum_jY_j\).
The fast exit event gives
\(\operatorname{Var}(\tau_m)\ge c_0m^4/4\) for \(m\ge2\), and
\(\tau_1=1\). Thus \(\E Y_j^4\le C(\E Y_j^2)^2\) by the
exit-time bounds. Independence gives
\[
 \E U^4=\sum_j\E Y_j^4+6\sum_{i<j}\E Y_i^2\,\E Y_j^2
 \le C(\E U^2)^2 .
\]
If \(\E U^2>0\), H\"older's inequality gives
\(\E U^2\le(\E|U|)^{2/3}(\E U^4)^{1/3}\), hence
\(\E|U|\ge c(\E U^2)^{1/2}\). Since \(U\) is centered,
\[
 \tfrac12\E|U|=\E U_-\le(\E U^2)^{1/2}\Prb(U\le0)^{1/2}.
\]
Thus \(\Prb(U\le0)\ge c'>0\), also true at zero variance.
This event depends only on the remaining walks. Together with
the first \(L\) fast exits it gives completion by \(n\) with
probability at least \(c_0^L c'\), uniformly for all large \(n\).
For each \(n\) extend this policy by zero increments after
time \(n\). The policy may depend on \(n\), since the supremum
in \(\V\) is taken separately at each horizon. Thus, for all
large \(n\),
\[
 \V(S_n^*>p\theta t_n)\ge\V(\|S_n\|>p\theta t_n)
 \ge c_0^L c'>0 .
\]
This gives divergence for every \(r\ge1\) since
\(\sum_n n^{r-2}=\infty\).

\shead{Loss under a fixed plan}
For \(j/n\in J\), replacing the maximizer 2 by any other integer
in the definition of \(h_\theta\) costs at least \(\theta/2\),
as seen by checking 1 and 3. Under a fixed plan the number of
steps on each axis is deterministic. Conditioning on all but
the last sign on a used axis leaves two consecutive alternatives
\(z-1,z+1\) on the parity lattice. At most one has absolute
value 2. Thus \(\Prb(|Z_j|=2)\le1/2\), also for an unused axis.
The right side of \eqref{budget}
therefore decreases by at least
\(\theta\#\{j:j/n\in J\}/(4n)\) for these plans.
For each independent product use \eqref{az} with its own
expected terminal norm. The error probabilities at any fixed
positive multiple of \(t_n\) are summable since \(2/p-1>0\).
Borel--Cantelli at a countable sequence of tolerances decreasing
to zero gives the claimed almost sure gap.
\end{proof}

\begin{corollary}\label{boundary}
For each \(1<p<2\) two compact families with common compact
support can have the same positive finite threshold for every
\(r\ge1\), with convergence at equality for one and divergence
for the other.
\end{corollary}
\begin{proof}
Keep the axes and change the weights. Choose \(0<d<1/p-1/2\)
and put \(w'_j=(1-(j+1)^{-d})w_j\). Write \(b'_n\) for the new
values. The diagonal map \(D e_j=(w'_j/w_j)e_j\) on \(\ell_1\)
has a bounded inverse since \(1-2^{-d}\le w'_j/w_j\le1\).
Push each kernel forward by \(D\) and evaluate it at the history
recovered via \(D^{-1}\). Interchanging \(D\) and \(D^{-1}\) gives
the reverse transfer. Both preserve the signed counts.
Put \(a'=a+d<1/2\), \(p'=1/(1-a')\) and \(\theta'=D_{a'}^{a'}\).
Under either transfer the loss in expected norm is bounded by
\(\sum_j j^{-a'}\E|Z_j|\), since \(w_j-w'_j\le j^{-a'}\).
These counts obey exactly the same square budget as in
\eqref{budget}. Applying that inequality with \(a'\) (including
the upper integral bound on the right sum) gives
\[
 0\le (b_n-b'_n)/t_n\le p'\theta' n^{-d}.
\]
Here the lower bound uses the inverse transfer, and the upper
bound uses the forward transfer of a maximizing policy.
Consequently \(b'_n/t_n\to p\theta\). The origin and the two
sequences of signed poles form a common compact support, since
both weights tend to zero. Both families thus have finite
Choquet moments of every positive order. Theorem~\ref{fixed}
gives the common threshold \(p\theta\) for every \(r\ge1\).

For the modified family the counts \(Z'_j=(S_n)_j/w'_j\) are
integers and still satisfy \(\sum_j\E[(Z'_j)^2]\le n\).
For \(j/n\in J\) the modified objective at every integer \(m\ge1\)
in \eqref{budget} loses at least
\((7\theta/2)(j+1)^{-d}\) from the change of weight. At \(m=0\)
the gap from \(h_\theta(j/n)\) is at least \(3\theta\) by testing
\(m=2\). Thus the gap is at least \(3\theta(j+1)^{-d}\)
for every integer \(m\ge0\). There are \(n|J|+O(1)\) such indices
and on them \((j+1)^{-d}\ge c_J n^{-d}\) for a constant \(c_J>0\).
Since the original right sum for \(h_\theta\) is bounded by
its integral, \(b'_n/t_n\le p\theta-c n^{-d}\) for large \(n\),
for some \(c>0\). By \eqref{az} with \(R=1\) and
\(t=c n^{1/p-d}\), the maximal probabilities at \(p\theta\)
are at most
\(\exp(-c' n^{2/p-1-2d})\). This gives convergence for every
\(r\ge1\). Proposition~\ref{axes} gives divergence for the original
family.
\end{proof}

\subsection{When feedback changes the strong law itself}

One compact family separates the two strong laws simultaneously
for all \(1<p<2\). Start with a nonreflexive space of Rademacher
type 2 as in James \cite{James}. By Eberlein--\v{S}mulian the
closed span of a bounded sequence with no weakly convergent
subsequence is separable and nonreflexive. It inherits type 2
and has martingale type index 1 by \cite{Pis}. Thus \(A_s=\infty\)
for \(1<s<2\) by Proposition~\ref{geo}.

Apply Lemma~\ref{witness} with \(p_j\downarrow1\). For each
\(p>1\), eventually \(N_j^{1/p_j}\ge N_j^{1/p}\). Thus one
feedback law gives infinite normalized limsup on a common
probability-one event for all such \(p\). For each
independent plan the steps have the joint law of \(\eps_i v_i\)
with deterministic \(\|v_i\|\le1\), allowing \(v_i=0\).
Rademacher type 2 bounds its expected norm by \(C\sqrt n\).
As above, \eqref{az} gives the strong law, first on a countable
set of exponents increasing to 2 and then for every \(1<p<2\).
Indeed, convergence at any one exponent implies convergence
at every smaller positive exponent.

\clearpage
\appendix
\renewcommand{\theequation}{\thesection.\arabic{equation}}
\section{A reflexive space separating the radius test from martingale type}\label{sec:tree}

\begin{theorem}\label{treesep}
For every \(1<p<2\) there is a separable reflexive real Banach space
\(X\) satisfying \eqref{rad} for which no finite constant \(C\) gives
\[
 \E\norm{\sum_i d_i}\le C\left(\sum_i\E\|d_i\|^p\right)^{1/p}
\]
for all finite dyadic martingale difference sequences with deterministic
step norms.
\end{theorem}

\shead{Proof strategy}
We build finite-dimensional spaces \(X_H\) using two trees. On the
first tree certain splits increase the sum of the \(q\)-th powers of
the weights, where \(q=p/(p-1)\). A martingale on the second tree
uses the resulting weights in a prescribed order. The gain in
\eqref{fail} occurs on every path.

For the upper bound we allow any number of steps and any admissible
choice of directions in a finite Hilbert sum of these spaces. Dualizing
once at the terminal sum produces two estimates in \eqref{energy},
one for revealing a sign and one for revealing a mark. A decomposition
by intervals converts the sign estimate into \eqref{layer}.
Lemma~\ref{inputcount} controls the multiplicity of each input.
The mark estimate then bounds changes in the distribution of the
maximizing path. This last step matters because the direction can
depend on the current radius.

\Needspace{8\baselineskip}
\shead{Indices used in the proof}
The three orders below have different roles.
\begin{itemize}
\item A node \(I=(a_I,b_I]\) of the ordered interval tree consists
of consecutive leaf indices \(l\in\{1,\ldots,D(H)\}\). Its mark \(w\)
records special branches. The word \(\alpha\) records the next \(h\)
special branches. The integer \(k\) counts intervening ordinary edges.
\item A path \(\xi\in\{\pm1\}^{D(H)}\) indexes a functional.
A cut \(t\) fixes the prefix \(\xi_{\le t}\). When the path is
selected using the terminal sum, its law can depend on all observations.
\item A test has times \(1\le i\le n\), with a mark \(r_i\) and a fair
sign \(\eps_i\) at each time. The test horizon \(n\) is arbitrary,
independently of \(D(H)\). The strategy sees \(r_i\) before \(\eps_i\).
\end{itemize}

\subsection{The space and the lower bound}\label{sec:construction}

Throughout the appendix put
\[
 q=p/(p-1)>2,\quad \delta=1/2-1/q,\quad
 \beta=(1/q-\delta)_+,\quad \gamma=2^{-(1/q+\beta)/2}.
\]
We need \(2^{1/q}\gamma>1\) for the lower bound and
\(2^\beta\gamma<1\) for the upper bound. The latter constraint
comes from the \(2^h\) possible words in \eqref{good}. Since
\(\beta=(2/q-1/2)_+\), it vanishes for \(q\ge4\) and satisfies
\(0<\beta<1/q\) for \(2<q<4\). The displayed choice lies strictly
between \(2^{-1/q}\) and \(2^{-\beta}\) in both cases.
Constants \(C_p\) depend only on \(p\) and may change at each use.

Fix an integer \(H\ge1\). Order the binary words \(w\) of length
at most \(H\) by preorder, visiting a word before its left and then
its right subtree. Thus \(v\prec w\) means strictly earlier in this
total order, including earlier disjoint subtrees. In this order set
\begin{equation}\label{length}
 L_w=\left\lceil
 \frac{16q(H+1)}{\min(\delta,1/q)}
 \left(1+\sum_{v\prec w} L_v\right)\right\rceil .
\end{equation}
Start at a root marked by the empty word. On entering a group marked
\(w\), perform \(L_w\) levels of ordinary binary splitting, keeping the
mark \(w\) through the bottom level. If \(|w|=H\), the bottom nodes are
leaves. Otherwise each bottom node splits once more, by a special split,
into children marked \(w0,w1\), and the construction continues from
both. A mark may occur on many disjoint copies of the same subtree.

Give the root weight 1. The child-to-parent weight ratio is
\(2^{-1/q}\) at an ordinary split and \(\gamma\) at a special split.
Number the leaves \(1,\ldots,D\) from left to right. Each node
\(I=(a_I,b_I]\) is an interval of leaf indices with weight \(s_I\).
Write \(s_l\) for the weight of leaf \(l\), and \(\mathcal T_H\)
for the set of all nodes. An ordinary split preserves the sum of
the \(q\)-th powers of the weights since \(2(2^{-1/q})^q=1\).
A special split multiplies it by \(2\gamma^q\). Every path contains
exactly \(H\) special splits. Induction on the remaining number of
such splits gives
\begin{equation}\label{explode}
 \sum_{l=1}^D s_l^q=(2\gamma^q)^H .
\end{equation}

Use real coordinates \(x_{l,\eta}\), \(1\le l\le D\),
\(\eta\in\{\pm1\}^{l-1}\). For \(\xi\in\{\pm1\}^D\) set
\begin{align}
 F_I(x,\xi)&=s_I^{-1}\sum_{l\in I}s_l\,\xi_l x_{l,\xi_{<l}},
 &U_{I,u}(x)&=\max_{\xi_{\le a_I}=u}|F_I(x,\xi)|,\notag\\*
 \|x\|_{X_H}^2&=\sum_{I\in\mathcal T_H}
 \sum_{u\in\{\pm1\}^{a_I}} U_{I,u}(x)^2 .
 \label{xnorm}
\end{align}
Each \(U\) is a seminorm and the leaf terms include all absolute
coordinate values. This defines a norm. For a partition of \(I\)
into descendant nodes \(K\) we have \(F_I=\sum_K(s_K/s_I)F_K\).
In particular, at a binary split of the root, the terms below it
in \eqref{xnorm} form one left block and one right block for each
possible sign history on the left. This follows by grouping the
prefixes of the right subtree by their restrictions to the left.
Take \(X=(\bigoplus_{H\ge1}X_H)_{\ell_2}\), which is separable and
reflexive since each \(X_H\) is finite dimensional.

For the coordinate vector \(e_{l,\eta}\) only ancestors of \(l\), including the leaf,
contribute. At each such \(I\), the unique contributing prefix is
\(\eta|_{a_I}\). It extends to \(\eta\) up to \(l-1\), giving the
value \(s_l/s_I\) in the maximum. Both edge ratios are at most
\(\gamma<1\), so
\[
 \|e_{l,\eta}\|^2=\sum_{I\ni l}(s_l/s_I)^2\le (1-\gamma^2)^{-1},
\]
independently of \(\eta\). For independent fair signs \(\xi_l\),
take \(d_l=\xi_l s_l^{q-1}e_{l,\xi_{<l}}\). These are dyadic
differences of deterministic norms. On every path the root term
in \eqref{xnorm} gives
\[
 \Big\|\sum_l d_l\Big\|
 \ge F_{(0,D]}\Big(\sum_l d_l,\xi\Big)
 =\sum_l s_l\,\xi_l^2 s_l^{q-1}=\sum_l s_l^q .
\]
Since \((q-1)p=q\), the denominator of the ratio in
Theorem~\ref{treesep} is at most
\((1-\gamma^2)^{-1/2}(\sum_l s_l^q)^{1/p}\). By \eqref{explode}
the ratio is at least
\begin{equation}\label{fail}
 \sqrt{1-\gamma^2}\,(2^{1/q}\gamma)^H\longrightarrow\infty .
\end{equation}
It remains to prove \eqref{rad} uniformly in the components.

\subsection{Duality and the two revelations at each time}\label{sec:reveal}

Work in any finite Hilbert sum of the \(X_H\), with distinct \(H\).
Consider first radii \(\rho_i\) normalized by \(n\E\rho_1^p=1\).
The terms with \(\rho_i>1\) contribute at most
\(n\E[\rho_1\ind_{\{\rho_1>1\}}]\le1\) in expected norm.
Keep the full values \(\rho_i\) as marks when replacing each
multiplier by \(\rho_i\ind_{\{\rho_i\le1\}}\). Two large radii
give the same truncated value zero, yet the original strategy may
distinguish them at later times.

More generally let \(r_i\) be i.i.d.\ marks of law \(\mu\) on a
finite set, independent of the i.i.d.\ fair signs \(\eps_i\).
We take the mark space to be the support of \(\mu\), discarding
marks of probability zero. Write
\(R_i=R(r_i)\), where \(R\) satisfies
\begin{equation}\label{normal}
 0\le R\le1,\qquad n\E R^p\le1,\qquad n\E R^2\le1 .
\end{equation}
Write
\[
 \F_i=\sigma(r_j,\eps_j:j\le i),\qquad
 \cH_i=\F_{i-1}\vee\sigma(r_i),\qquad
 S=\sum_{i=1}^n\eps_i R_i x_i ,
\]
where \(x_i\) is \(\cH_i\)-measurable and \(\|x_i\|\le1\).
In \eqref{normal} the last inequality follows from \(R^2\le R^p\).

For each output \(g=(H,I,u)\), fix an ordering of the extensions
of \(u\). Choose the first \(\xi_g\) with \(|F_I(S,\xi_g)|=U_{I,u}(S)\).
Put \(z_g=F_I(S,\xi_g)/\|S\|\) when \(S\ne0\) and zero otherwise.
Component projections in \(F_I\) are implicit. Then
\begin{equation}\label{dual}
 \sum_g z_g^2\le1,\qquad \|S\|=\sum_g z_g F_I(S,\xi_g).
\end{equation}
These choices are measurable since the path sets are finite. We make
them once, using the terminal sum \(S\), and use the same random pair
\((\xi_g,z_g)\) at every time \(i\). In particular, neither member of
the pair needs to be known when \(x_i\) is chosen.

Fix \(i,g\). At a cut \(a_I\le t\le b_I\) put
\(D_t(v)=\{(\xi_g)_{\le t}=v\}\) for each prefix \(v\) of length
\(t\). Suppressing \(i,g\), write
\begin{align*}
 m_t(v)&=\E[|z_g|\ind_{D_t(v)}\mid\cH_i],
 &\bar m_t(v)&=\E[|z_g|\ind_{D_t(v)}\mid\F_{i-1}],\\
  \sigma_t(v)&=\E[\eps_i z_g\ind_{D_t(v)}\mid\cH_i],
  & f_t(v)&=\sigma_t(v)/m_t(v).
\end{align*}
Here \(\sigma_t\) is a signed prefix mass, \(|\sigma_t|\le m_t\)
and \(0/0=0\). The arrays \(m_t\) are the marginals of the finite
measure \(m=m_{b_I}\) supported on extensions of \(u\). A prefix
through \(b_I\) determines \(F_I\) and all descendant functionals.
For fixed revealed data, \(f_t\) is a martingale in the prefix
filtration for \(m\), with \(|f_t|\le1\). Indeed, on each prefix
the sum of \(m_b f_b\) over extensions at any later cut \(b\) is
\(\sigma_t=m_t f_t\). This also covers zero masses. Since \(x_i\)
is already known at \(\cH_i\), we obtain
\begin{equation}\label{prefixdual}
 \E[\eps_i z_g F_I(x_i,\xi_g)\mid\cH_i]
 =\int f_{b_I} F_I(x_i,\xi)\dd m(\xi).
\end{equation}
Indeed, the integral is the sum of
\(\sigma_{b_I}(v)F_I(x_i,v)\) over the prefixes \(v\) at \(b_I\).
By linearity for each fixed path and the \(\cH_i\)-measurability
of \(R_i\), \eqref{dual} now gives
\[
 \E\|S\|=\sum_{i,g}\E\left[
 R_i\int f_{b_I}F_I(x_i,\xi)\dd m(\xi)\right].
\]
Here both \(m\) and \(f\) depend on \(i,g\). All Euclidean norms of
arrays use counting measure on the corresponding prefixes. Define
\[
 e_{i,g,t}=\|\sigma_t\|_2^2,\qquad
 u_{i,g,t}=\|m_t-\bar m_t\|_2^2 .
\]
For every fixed \(g,t\),
\begin{equation}\label{energy}
 \sum_i\E e_{i,g,t}\le\E z_g^2,\qquad
 \sum_i\E u_{i,g,t}\le\E z_g^2 .
\end{equation}
Indeed, fix \(g,t,v\) and set \(Z=z_g\ind_{D_t(v)}\). Along the
filtration \(\F_{i-1}\subset\cH_i\subset\F_i\), we have
\begin{align*}
 \E[Z\mid\F_i]-\E[Z\mid\cH_i]&=\eps_i\sigma_t(v),\\
 \E[|Z|\mid\cH_i]-\E[|Z|\mid\F_{i-1}]&=m_t(v)-\bar m_t(v).
\end{align*}
For the first identity, \(\F_i\) adds only a fair sign to
\(\cH_i\). The half-sum of the two conditional values of
\(\E[Z\mid\F_i]\) is \(\E[Z\mid\cH_i]\) and their half-difference
(positive sign first) is \(\E[\eps_i Z\mid\cH_i]=\sigma_t(v)\).
As \(i\) varies, each row consists of increments of
one martingale, with terminal variable \(Z\) or \(|Z|\), respectively.
The increments used in each row are orthogonal across \(i\).
Each row separately costs at most \(\E Z^2\) in total mean square.
Summing over \(v\) gives \eqref{energy} because the prefix events
partition the sample space. We need no orthogonality between rows.

Define \(B_m(a,b)=\|m_a\|_2^2-\|m_b\|_2^2\) for \(a\le b\).
This difference is additive over consecutive cut intervals.
Within each parent the drop is the sum of products of the masses
of ordered pairs of distinct children at the later cut, hence
is nonnegative.

\Needspace{14\baselineskip}
\begin{lemma}\label{prefix}
For \(a_I\le a\le b\le a_K\) and a descendant \(K\) of \(I\),
\[
 \left|\int(f_b-f_a)F_K(x,\xi)\dd m\right|
 \le\sum_{|v|=a_K} c_v U_{K,v}(x),\qquad
 c_v=m_{a_K}(v)|f_b(v)-f_a(v)| ,
\]
where functions of shorter prefixes are evaluated by restriction.
The coefficients satisfy
\[
 \sum_v c_v^2\le2\min\{B_m(a,b),e_{i,g,a}+e_{i,g,b}\}.
\]
There is a separate leaf case, with \(a=a_K\) and \(b=b_K=a_K+1\).
Here \(b\le a_K\) is no longer imposed. The integral has the same
upper bound with coefficients
\[
 c_v=\sum_{\zeta=\pm1}m_b(v,\zeta)
       |f_b(v,\zeta)-f_a(v)|,\qquad |v|=a_K.
\]
Now \(\sum_v c_v^2\le 4\min\{B_m(a,b),e_{i,g,a}+e_{i,g,b}\}\).
In both cases \(c_v\ne0\) requires \(v|_{a_I}=u\), since the
measure is supported on extensions of \(u\).
\end{lemma}
\begin{proof}
Integrating over each prefix of length \(a_K\) gives the first
inequality. Refining from \(b\) to \(a_K\) preserves \(f_b-f_a\)
on each part and can only decrease the sum of squared coefficients.
For a fixed prefix \(u'\) at length \(a\), sum over its extensions
\(v,v'\) at length \(b\).
If \(m_a(u')=0\) all its extensions have zero mass. Otherwise,
\(f_a(u')\) is their weighted mean with weights \(m_b(v)/m_a(u')\).
Use \(m_b(v)^2\le m_a(u')m_b(v)\) and the weighted variance identity
to obtain
\begin{align*}
 \sum_v m_b(v)^2|f_b(v)-f_a(u')|^2
 &\le\tfrac12\sum_{v,v'} m_b(v)m_b(v')|f_b(v)-f_b(v')|^2\\
 &\le 2\left(m_a(u')^2-\sum_v m_b(v)^2\right).
\end{align*}
For the other bound, use \((A-B)^2\le2A^2+2B^2\).
The first term sums to \(2\sum_v\sigma_b(v)^2\), and the second
is at most \(2 f_a(u')^2m_a(u')^2=2\sigma_a(u')^2\).
Sum over the starting prefixes. For a leaf \(F_K\) is bounded by
the same \(U_{K,v}\) for either last sign. Combining the two child
coefficients costs at most a factor of two in their squared sum.
\end{proof}

\subsection{Ordinary runs and an exact decomposition}\label{sec:decompose}

Write \(W=(H,w)\) for the group of nodes marked \(w\) in one tree,
and \(g\in W\) if its interval belongs to the group. For an output
interval \(I\) let \(d_I\) be its number of ordinary levels remaining
in this run. Fix \(h\ge0\) and a binary word \(\alpha\) of length \(h\)
with \(|w|+h\le H\). Starting at \(I\), retain both children at each
ordinary split. At each of the next \(h\) special splits retain
the child specified by the corresponding letter of \(\alpha\), with
\(0\) meaning left. Stop just after the last prescribed split.
Write \(\mathcal J(I,\alpha)\) for the intervals reached, with
\(\mathcal J(I,\varnothing)=\{I\}\). The \(J\)'s for one word
are disjoint. Taking all words of one length gives a partition of
\(I\) because each special choice is determined by the leaf.
Let \(P=|\mathcal J(I,\alpha)|\). Each \(J\) has \(N\) bottom cells
in its own ordinary run. With \(\alpha|j\) denoting the first \(j\)
letters, we have
\begin{equation}\label{counts}
\begin{array}{c|cc}
 & \log_2 P & \log_2 N\\ \hline
 h=0 & 0 & d_I\\
 h\ge1 & d_I+\sum_{j=1}^{h-1}L_{w(\alpha|j)} & L_{w\alpha}.
\end{array}
\end{equation}
Indeed, each retained ordinary split doubles the number of copies
and a prescribed special branch leaves it unchanged. The relative
weight of \(J\) is \(\gamma^hP^{-1/q}\). After \(j\) further
ordinary levels the relative weight is \(\gamma^h(P2^j)^{-1/q}\).

In \eqref{prefixdual} first remove the initial term
\(\int f_{a_I}F_I\dd m\). Its absolute value is at most
\(|\sigma_{a_I}(u)|U_{I,u}(x_i)\). By Cauchy--Schwarz in \(g\)
and \eqref{xnorm}, the sum over \(g\) is at most
\(\|x_i\|(\sum_g e_{i,g,a_I})^{1/2}\). Multiplying
by \(R_i\), taking expectations and summing in \(i\), its total cost
is at most
\[
 (n\E R^2)^{1/2}\left(\sum_{i,g}\E e_{i,g,a_I}\right)^{1/2}\le1
\]
by \eqref{energy} and \(\sum_g\E z_g^2\le1\). The remaining
integral has coefficient \(f_{b_I}-f_{a_I}\).

For each run at \(J\), list its cells \(C_1,\ldots,C_N\) in order,
with cuts \(t_0=a_J<t_1<\cdots<t_N=b_J\). For a nonleaf cell \(C\)
write \(C^-\), \(C^+\) for its two special children and
\(m_C=a_{C^+}=b_{C^-}\). Suppress the arguments \(x_i,\xi\) of \(F\).
The contribution assigned to \(J\), before multiplication by \(s_J/s_I\),
is
\begin{align}
 D(J)={}&N^{-1/q}\sum_C \int(f_{a_C}-f_{a_J})F_C\dd m \notag\\
 &+N^{-1/q}\sum_{C\ {\rm leaf}}\int(f_{b_C}-f_{a_C})F_C\dd m\notag\\
 &+\gamma N^{-1/q}\sum_{C\ {\rm nonleaf}}\int(f_{m_C}-f_{a_C})F_{C^+}\dd m .
 \label{decomp}
\end{align}
To verify the decomposition, write
\(T(K)=\int(f_{b_K}-f_{a_K})F_K\dd m\).
Expanding \(F_J\) into cells, we may replace \(f_{b_J}\) against
\(F_C\) by \(f_{b_C}\), since \(F_C\) depends only on the prefix
through \(b_C\). Subtracting and adding \(f_{a_C}\) gives
\[
 T(J)=N^{-1/q}\sum_C
 \left(\int(f_{a_C}-f_{a_J})F_C\dd m+T(C)\right).
\]
For a nonleaf cell use \(F_C=\gamma(F_{C^-}+F_{C^+})\).
On the left, \(F_{C^-}\) is measurable at the cut \(m_C=b_{C^-}\).
The prefix martingale property and \(a_{C^-}=a_C\) give
\[
 \int(f_{b_C}-f_{a_C})F_{C^-}\dd m
 =\int(f_{m_C}-f_{a_C})F_{C^-}\dd m=T(C^-).
\]
On the right, insert \(f_{m_C}\) and use
\(a_{C^+}=m_C,\ b_{C^+}=b_C\). Thus
\[
 T(C)=\gamma\left(T(C^-)+T(C^+)
       +\int(f_{m_C}-f_{a_C})F_{C^+}\dd m\right).
\]
Only the two child terms remain to be expanded. Their common factor
\(\gamma N^{-1/q}\) is the ratio of each child's weight to \(s_J\).
Each iteration uses one more special split on its branch.
After \(H-|w|\) such splits all remaining cells are leaves.
The successive weight ratios telescope to \(s_J/s_I\), so summing
the terms of \eqref{decomp} over all runs gives
\[
 \int(f_{b_I}-f_{a_I})F_I\dd m
 =\sum_{h,\alpha}\sum_{J\in\mathcal J(I,\alpha)}(s_J/s_I)D(J).
\]

For fixed \(i,g,\alpha\) set
\begin{align}
 B_{i,g,\alpha}&=\sum_{J\in\mathcal J(I,\alpha)}B_m(a_J,b_J),\notag\\
 E_{i,g,\alpha}&=\frac1{PN}\sum_{J\in\mathcal J(I,\alpha)}
 \left(N e_{i,g,t_0}+\sum_{r=1}^N e_{i,g,t_r}
           +\sum_{C\ {\rm nonleaf\ cell\ of}\ J}e_{i,g,m_C}\right).
 \label{BE}
\end{align}
Each \(J\) uses its own cuts. There are \(N\) end cuts, at most
\(N\) special midpoints and the start cut with weight \(N\).
All these cuts are deterministic for fixed \(g,\alpha\). Thus
\eqref{energy} gives \(\sum_i\E E_{i,g,\alpha}\le3\E z_g^2\).
The full weight at the start accommodates the first two windows
in the following argument.

\begin{lemma}\label{ordinary}
For fixed \(i,g,\alpha\), the sum of \((s_J/s_I)D(J)\) over its
\(P\) intervals can be bounded in absolute value by nonnegative
linear combinations of the input seminorms \(U_{K,v}(x_i)\), grouped
by ordinary level \(0\le j\le\log_2N\). At level \(j\) use the
descendants \(K\) at that level and, at the last level, also the
special right children. With \(k=\log_2P+j\), the coefficient vector
at this level has Euclidean norm at most
\begin{equation}\label{layer}
 C\gamma^h 2^{-k/q}
 \min\{\sqrt{B_{i,g,\alpha}},\,2^{k/2}\sqrt{E_{i,g,\alpha}}\}.
\end{equation}
The two classes of inputs can be counted separately, with an absolute
constant \(C\).
\end{lemma}
\begin{proof}
For an ordinary interval \(K\) covering cells \(a+1,\ldots,a+l\)
inside \(J\), let \(\mathcal W_K\) be the preceding window of cut
indices, with a singleton at the left boundary. Set
\[
 \mathcal W_K=
 \begin{cases}
 \{0\},&a=0,\\
 \{a-l+1,\ldots,a\},&a\ge l,
 \end{cases}
 \qquad
 A_K=\frac{1}{|\mathcal W_K|}\sum_{r\in\mathcal W_K}f_{t_r}.
\]
Here \(l=N/2^j\) and \(a\) is a multiple of \(l\). Thus \(A_K\) is
known at the initial prefix of \(K\), \(A_J=f_{a_J}\) and
\(A_C=f_{a_C}\) for every cell. For example, when \(N=4\) the
windows at the two nontrivial levels are
\[
\begin{array}{c|cc|cccc}
 K & C_1\cup C_2 & C_3\cup C_4 & C_1 & C_2 & C_3 & C_4\\ \hline
 \mathcal W_K & \{0\} & \{1,2\} & \{0\}&\{1\}&\{2\}&\{3\}.
\end{array}
\]
For \(C_2\) the two cuts are \(t_1,t_0\), both used with full
weight. When \(N=1\), \(C_1=J\) and the first line of \eqref{decomp}
vanishes.

For the first line of \eqref{decomp}, telescope \(A_C-A_J\) along
the ancestors of \(C\). Since
\(N^{-1/q}\sum_{C\subseteq K}F_C=(s_K/s_J)F_K\), the result is
\[
 \sum_{K\subsetneq J\ {\rm in\ the\ run}}
 \frac{s_K}{s_J}\int (A_K-A_{\operatorname{par}(K)})F_K\dd m .
\]
At level \(j\ge1\) put \(K'=\operatorname{par}(K)\). Both
averages are known at the initial cut of \(K\). Thus before
multiplication by the weight ratio we can use the coefficients
\[
 c_{K,v}=m_{a_K}(v)\,|A_K(v)-A_{K'}(v)|,\qquad |v|=a_K .
\]
Take \(r,s\) independently and uniformly in the windows of \(K,K'\),
respectively, and write \(\operatorname{Av}_{r,s}\) for this average.
Set \(a'=\min(t_r,t_s)\), \(b'=\max(t_r,t_s)\). Jensen's inequality
applied to \(f_{t_r}-f_{t_s}\) and Lemma~\ref{prefix} give
\[
 \sum_v c_{K,v}^2\le 2\operatorname{Av}_{r,s}
 \min\{B_m(a',b'),e_{i,g,t_r}+e_{i,g,t_s}\}.
\]
Ordering each pair separately covers overlapping windows as well as
coincident cuts.

For the mass estimate, the parent starts after \(a\) cells if
\(K\) is a left child and after \(a-l\) cells otherwise. Its window
has length \(2l\) away from the boundary. All candidate cut indices
therefore lie in \([\max(0,a-3l),a]\). For each \(K\), first
bound every pair's mass drop by the drop over this one fixed
interval. Averaging leaves that bound unchanged. The elementary
interval \((t_{r-1},t_r]\) is covered only if \(r\le a<r+3l\).
Since \(a\) is a multiple of \(l\), at most three such spans
contribute. By additivity the sum of squared coefficients
before weights is at most \(6B_m(a_J,b_J)\).

For the energy estimate omit the vanishing difference at \(a=0\).
Only \(a=l\) still uses \(t_0\), with full parent weight. At each
level the windows are disjoint. A positive index therefore occurs
in at most one child window with weight \(1/l\) and one parent
window with weight \(1/(2l)\), the latter counted for both children.
Summing the squared coefficients over the disjoint \(J\)'s gives
the upper bound
\[
 C\sum_J\left(e_{i,g,t_0}+l^{-1}\sum_{r=1}^N e_{i,g,t_r}\right)
 \le C P2^j E_{i,g,\alpha}.
\]
Indeed \(P2^j/(PN)=1/l\). The factor \(N\) at \(t_0\) in
\eqref{BE} supplies \(N/l=2^j\ge1\) at that cut. Giving it the
same weight as the end cuts would supply only \(1/l\).

At \(j=\log_2 N\), apply the leaf part of Lemma~\ref{prefix} to
the second line of \eqref{decomp} and its first part to the third,
where \(a_{C^+}=m_C\). The cut intervals have disjoint interiors,
so their mass drops sum to at most \(B_{i,g,\alpha}\). Each cell
boundary occurs at most twice and each special midpoint at most
once. Thus the squared coefficients before weights are bounded by
both \(C B_{i,g,\alpha}\) and \(C PN E_{i,g,\alpha}\), even when
\(N=1\). Here \(PN=2^k\) at the last level. At any level, add
coefficients for the same input before taking the Euclidean norm,
using the triangle inequality for the two contributions at a leaf.
Restoring \(s_K/s_I=\gamma^h2^{-k/q}\) for ordinary inputs, with
one extra factor \(\gamma<1\) for special right children, proves
\eqref{layer}.
\end{proof}

\subsection{Counting inputs and averaging over histories}\label{sec:aggregate}

For each fixed \(W,h,\alpha\) define
\[
 P_\alpha=\min_{I\in W}P,\qquad Q_\alpha=\max_{I\in W} PN .
\]
For \(h\ge1\) take \(\alpha^-\) to be the immediate parent
word of \(\alpha\), and use the empty word when \(h=0\).
Replace the intervals used for the mass bound by the larger intervals
one special generation earlier. Write
\[
 \mathcal A_{g,\alpha}=\mathcal J(I,\alpha^-),\qquad
 P_\alpha^-=\max_{I\in W}|\mathcal J(I,\alpha^-)|.
\]
For \(h=0,1\), \(\mathcal A_{g,\alpha}=\{I\}\).
To distinguish \(P_\alpha^-\) from \(P_{\alpha^-}\), take \(h=2\)
and \(\alpha=bc\) with \(b,c\) single bits. In this case
\[
 P=2^{d_I+L_{wb}},\qquad P_\alpha=2^{L_{wb}},\qquad
 P_\alpha^-=2^{L_w},\qquad P_{\alpha^-}=1.
\]
Indeed \(d_I\) ranges from \(0\) to \(L_w\) in the group. Set
\begin{align*}
 B_{i,W,\alpha}&=\sum_{g\in W}\sum_{A\in\mathcal A_{g,\alpha}}
 B_m(a_A,b_A),&
 \bar B_{i,W,\alpha}&=\sum_{g\in W}\sum_{A\in\mathcal A_{g,\alpha}}
 B_{\bar m}(a_A,b_A),\\
 E_{i,W,\alpha}&=\sum_{g\in W} E_{i,g,\alpha},&
 Z_W^2&=\sum_{g\in W}\E z_g^2 .
\end{align*}
Each mass corresponds to the indicated \(i,g\). Within any
\(A\in\mathcal A_{g,\alpha}\) the retained \(J\)'s are disjoint.
Filling the gaps adds only nonnegative mass drops, so additivity gives
\(B_{i,W,\alpha}\ge\sum_{g\in W} B_{i,g,\alpha}\).
We have \(\sum_W Z_W^2\le1\) by \eqref{dual}. Groups with
\(Z_W=0\) have zero contributions almost surely and are omitted.

\begin{lemma}[Counting the input indices]\label{inputcount}
Index the input seminorms by \((H,K,v)\). Keep the ordinary inputs
(including leaves) and the special right children in separate
classes. Fix \(i,h\). Within either class the following hold.
\begin{enumerate}
\item At fixed \(k\) an input with a nonzero coefficient determines
its output \(g\) uniquely.
\item Taking the union over all \(k\), each input still determines
the pair \((W,\alpha)\) uniquely.
\end{enumerate}
\end{lemma}
\begin{proof}
For an ordinary input the segment from \(I\) to \(K\) contains
\(k=\log_2 P+j\) ordinary and \(h\) special edges. Thus ascending
\(k+h\) edges recovers \(I\). For an extra right child ascend
\(k+h+1\) edges. In either case \(m\) is supported on extensions
of \(u\), so a nonzero coefficient forces \(u=v|_{a_I}\), also
after the two last signs are combined at a leaf. This recovers
\(g=(H,I,u)\). The unique descent from \(I\) to \(K\) then fixes
the copy \(J\) and the position in its run. For a special right
child omit the last edge when reading this descent.

The mark of an ordinary input is \(w\alpha\). For a special right
child its mark is \(w\alpha 1\), from which we first remove the
last \(1\). The last \(h\) letters of \(w\alpha\) give \(\alpha\),
and the remaining prefix together with \(H\) gives \(W\).
For \(h=0\) the suffix is empty. This argument uses no value of \(k\).
\end{proof}

Fix \(i,W,h,\alpha\). For one class let \(c_{g,k}\) be the
nonnegative coefficient vector in Lemma~\ref{ordinary}, indexed by
all inputs in that class. Use zeros for missing levels and unused
inputs. At fixed \(k\) these vectors have disjoint supports as \(g\)
varies by Lemma~\ref{inputcount}. Thus \eqref{layer} gives
\begin{align*}
  \left\|\sum_{g\in W}c_{g,k}\right\|_2^2
  &=\sum_{g\in W}\|c_{g,k}\|_2^2\\
  &\le C^2\gamma^{2h}2^{-2k/q}
  \sum_{g\in W}\min\{B_{i,g,\alpha},2^k E_{i,g,\alpha}\}\\
  &\le C^2\gamma^{2h}2^{-2k/q}
 \min\{B_{i,W,\alpha},2^k E_{i,W,\alpha}\}.
\end{align*}
An input can occur again at a different \(k\). The triangle
inequality gives
\(\|\sum_{k,g}c_{g,k}\|_2\le\sum_k\|\sum_g c_{g,k}\|_2
\le C\gamma^h A_{i,W,\alpha}\),
where
\begin{equation}\label{coef}
 A_{i,W,\alpha}=
 \sum_{k=\log_2P_\alpha}^{\log_2 Q_\alpha}2^{-k/q}
 \min\{\sqrt{B_{i,W,\alpha}},\,2^{k/2}\sqrt{E_{i,W,\alpha}}\}.
\end{equation}
By the second part of Lemma~\ref{inputcount}, distinct
\((W,\alpha)\) use disjoint input sets within each class at this
\(h\). Their squared input seminorms sum to at most \(\|x_i\|^2\)
by \eqref{xnorm}. Apply Cauchy--Schwarz to each class separately
and then add, allowing overlaps between the classes.
Absorbing the factor two into \(C\), we bound the sum of the absolute
group contributions at depth \(h\) by
\begin{equation}\label{agg}
 C\gamma^h\|x_i\|
 \left(\sum_{W,\,|\alpha|=h}A_{i,W,\alpha}^2\right)^{1/2}.
\end{equation}
Throughout we sum only over existing groups.

Let \(\dd\lambda=n\dd\mu\). For arrays \(Y_i\) measurable at
\(\cH_i\), let \(\E_r Y_i\) be the average over the past with
\(r_i=r\), for \(r\) in the support of \(\mu\).
Independence leaves the law of the past unchanged. For a fixed
\(W,h\) suppress \(W\) on the left below. Put
\[
 \mathcal M_r Y=\frac{1}{n Z_W^2}\sum_i \E_r Y_i,
 \qquad
 \int\mathcal M_r Y\dd\lambda(r)=\frac{1}{Z_W^2}\sum_i\E Y_i .
\]
Define
\begin{align*}
 a_\alpha(r)^2&=\mathcal M_r A_{\cdot,W,\alpha}^2,&
 b_\alpha(r)&=\mathcal M_r B_{\cdot,W,\alpha},\\
 e_\alpha(r)&=\mathcal M_r E_{\cdot,W,\alpha},&
 b_\alpha^0&=\mathcal M_r \bar B_{\cdot,W,\alpha}.
\end{align*}
The last number is independent of \(r\) since \(\bar m\) uses
only the past. Integrating \(e_\alpha\) recovers
\(Z_W^{-2}\sum_i\sum_{g\in W}\E E_{i,g,\alpha}\le3\) by \eqref{BE}.
For each level, the norm of the minimum in \eqref{coef} is at most
the smaller of the two norms. The triangle inequality for
\(Y\mapsto(\mathcal M_r Y^2)^{1/2}\) therefore gives
\[
 a_\alpha\le\sum_{k=\log_2 P_\alpha}^{\log_2 Q_\alpha}
       \min\{2^{-k/q}\sqrt{b_\alpha},2^{k\delta}\sqrt{e_\alpha}\}.
\]
Consequently
\begin{equation}\label{three}
 a_\alpha\le C_p\min\left\{P_\alpha^{-1/q}\sqrt{b_\alpha},\
 Q_\alpha^\delta\sqrt{e_\alpha},\
 b_\alpha^\delta e_\alpha^{1/q}\right\}.
\end{equation}
Sum either geometric series for the first two bounds. For the
third, suppose \(b_\alpha e_\alpha>0\) and split the sum at
\(2^k=b_\alpha/e_\alpha\). The lower range costs at most
\(C_p\sqrt{e_\alpha}(b_\alpha/e_\alpha)^\delta\). The upper range
costs at most \(C_p\sqrt{b_\alpha}(b_\alpha/e_\alpha)^{-1/q}\).
Both expressions equal \(C_p b_\alpha^\delta e_\alpha^{1/q}\).
If either variable vanishes then \(a_\alpha=0\).

\subsection{What the current radius can change}\label{sec:prior}

The posterior mass \(b_\alpha(r)\) can depend on the current mark.
Here is a two-step example in \(X_1\). Use equiprobable marks \(0,1\)
with radii \(R(0)=1/4,\ R(1)=1/2\), satisfying \eqref{normal}.
Take \(x_1=0\) and let \(x_2\) be the normalized coordinate vector
at \((2,\eta)\), where \(\eta=+1\) if \(r_1=0\) and \(\eta=\eps_1\)
otherwise. For fixed \(\eta\) the terminal vector is a nonzero
scalar multiple of the same coordinate vector. Our fixed ordering
breaks ties independently of the scalar, so neither the chosen
extensions nor the absolute coefficients \(|z_g|\) change.
Given \(\cH_2\), the index \(\eta\) is fixed.
For each output the corresponding \(m\) is therefore supported on
at most one path, and every prefix refinement has zero drop.
The same holds given \(\cH_1\) on \(r_1=0\). On \(r_1=1\),
conditioning on \(\cH_1\) leaves \(\eps_1\) fair. A path maximizing the root
functional must start with \(\eta\). The two equiprobable paths
selected for the root have the same absolute coefficient
\(c=s_2/\|e_{2,(+1)}\|>0\) by \eqref{xnorm} and \eqref{dual}.
For the root group
\(W=(1,\varnothing)\) we have \(Z_W^2\ge c^2\), and the root
alone gives a drop of \(c^2-2(c/2)^2\) at time one. As \(n=2\),
\[
 b_\varnothing(0)=0,\qquad
 b_\varnothing(1)\ge\frac{c^2-2(c/2)^2}{2Z_W^2}>0.
\]
A zero drop \(B_m(a,b)\) concerns refinement in the path
variable. It does not assert \(m_t=\bar m_t\) when the mark is
revealed. We first allocate mass before the current mark is observed,
and then estimate the change.

\begin{lemma}\label{prior}
For each \(W,h\) we have \(0\le b_\alpha^0\le1\),
\(\sum_{|\alpha|=h}b_\alpha^0\le2\). There are nonnegative functions
\(g_\alpha\) such that
\begin{equation}\label{error}
 \int g_\alpha\dd\lambda\le 2(P_\alpha^-)^2,\qquad
 b_\alpha\le b_\alpha^0+\sqrt{8g_\alpha}+g_\alpha .
\end{equation}
\end{lemma}
\begin{proof}
For a fixed output and a fixed word \(\alpha\), the intervals
in \(\mathcal A_{g,\alpha}\) are disjoint, so their total drop is
at most \(\|\bar m_{a_I}\|_2^2\). For \(h\ge1\) the intervals
of all distinct parent words partition \(I\) by construction.
Both children of a parent use the same intervals. Thus additivity
at fixed \(i,g\) gives
\[
 \sum_{|\alpha|=h}\sum_{A\in\mathcal A_{g,\alpha}}B_{\bar m}(a_A,b_A)
 =2B_{\bar m}(a_I,b_I).
\]
For \(h=0\) we count \(I\) only once.
The prior mass is supported on \(u\) at \(a_I\). Hence
\[
 \E_r\|\bar m_{a_I}\|_2^2
 =\E\left[\bigl(\E[|z_g|\mid\F_{i-1}]\bigr)^2\right]
 \le \E z_g^2 .
\]
Summing over \(g\) and applying \(\mathcal M_r\) proves both
prior bounds.
Set
\[
 g_\alpha(r)=P_\alpha^-\,\mathcal M_r
 \left(\sum_{g\in W}\sum_{A\in\mathcal A_{g,\alpha}}
 (u_{i,g,a_A}+u_{i,g,b_A})\right).
\]
Count both endpoints of every interval, with multiplicities.
For a fixed \(g\) these at most \(2P_\alpha^-\) cuts are independent
of \(i\) and of the observations. We can therefore sum in \(i\)
at each cut before applying \eqref{energy}. The integration identity
for \(\mathcal M_r\) yields
\[
 \int g_\alpha\dd\lambda
 \le \frac{P_\alpha^-}{Z_W^2}
 \sum_{g\in W} 2|\mathcal A_{g,\alpha}|\,\E z_g^2
 \le 2(P_\alpha^-)^2 .
\]
For any endpoint \(t\),
\[
 \left|\|m_t\|_2^2-\|\bar m_t\|_2^2\right|
 \le2\|\bar m_t\|_2\sqrt{u_{i,g,t}}+u_{i,g,t}.
\]
Sum over all endpoints of all outputs and apply \(\mathcal M_r\).
The normalized sum of \(\|\bar m_t\|_2^2\) is bounded by
\(2P_\alpha^-\), since each prior endpoint norm is at most
the prior norm at \(a_I\) by refinement and
\(\mathcal M_r(\sum_{g\in W}\|\bar m_{a_I}\|_2^2)\le1\)
by the prior calculation.
The normalized sum of \(u_{i,g,t}\) is \(g_\alpha/P_\alpha^-\).
By Cauchy--Schwarz and \(P_\alpha^-\ge1\),
\[
 |b_\alpha-b_\alpha^0|
 \le 2(2P_\alpha^-)^{1/2}(g_\alpha/P_\alpha^-)^{1/2}
        +g_\alpha/P_\alpha^-
 \le \sqrt{8g_\alpha}+g_\alpha .
\]
\end{proof}

\subsection{Separation of scales and the final sum}\label{sec:gaps}

Fix \(W=(H,w)\). For \(h\ge2\) group the words \(\alpha\) into
sibling pairs and order the parents \(\tau=\alpha^-\) by preorder.
The siblings have the same \(P_\alpha=P(\tau)\) by \eqref{counts}.
Set \(Q(\tau)=\max_{\alpha^-=\tau}Q_\alpha\).
Writing \(\tau'\) for the next parent when it exists, we claim
\begin{equation}\label{gaps}
\begin{aligned}
 P_\alpha^{-1/q}P_\alpha^- &\le 2^{-8q(H+1)},\\
 (Q(\tau)/P(\tau'))^\delta &\le 2^{-8q(H+1)},\qquad
 P(\tau')\ge 2^q P(\tau).
\end{aligned}
\end{equation}
Indeed set \(S(v)=\sum_{u\prec v}L_u\). By \eqref{length},
\(\min(\delta,1/q)L_v\ge16q(H+1)(1+S(v))\).
The group includes bottom nodes with \(d_I=0\), and always
\(d_I\le L_w\). Thus \eqref{counts} gives
\[
 \log_2 P(\tau)\ge L_{w\tau},
 \qquad \log_2 P_\alpha^-\le S(w\tau).
\]
It follows that \(L_{w\tau}/q-S(w\tau)\ge8q(H+1)\).
In preorder the entire subtree at \(w\tau\) precedes \(w\tau'\)
since these two words have equal length. For either sibling
\(\alpha=\tau b\), the exponent \(\log_2(PN)\) in \eqref{counts}
is bounded by the sum of the lengths along the chain from \(w\)
through \(w\tau b\). Each of these lengths occurs once in
\(S(w\tau')\). Consequently
\[
 \log_2 Q(\tau)\le S(w\tau'),\qquad
 \log_2 P(\tau')\ge L_{w\tau'} .
\]
Now \(\delta(L_{w\tau'}-S(w\tau'))\ge8q(H+1)\), giving
the second bound. The last follows since
\(P(\tau')/P(\tau)\ge P(\tau')/Q(\tau)\ge 2^{8q(H+1)/\delta}\).
For \(h=0,1\) we have \(P_\alpha=P_\alpha^-=1\), even though
\(P=2^{d_I}\) can exceed one when \(h=1\).
Neither case requires a gap.

Write \(a_\alpha^{(1)}=a_\alpha\ind_{\{g_\alpha\le2^{-4h}\}}\)
and \(a_\alpha^{(2)}=a_\alpha-a_\alpha^{(1)}\). On the second set
\(g_\alpha>2^{-4h}\), so \(1\le2^{4h}g_\alpha\) and
\(\sqrt{g_\alpha}\le2^{2h}g_\alpha\). By \eqref{error} and
\(b_\alpha^0\le1\), we have
\(\sqrt{b_\alpha}\le C2^{2h}\sqrt{g_\alpha}\). Combining the
first branch of \eqref{three} with \eqref{error} gives
\[
 \|a_\alpha^{(2)}\|_{L^2(\lambda)}
 \le C_p 2^{2h}P_\alpha^{-1/q}P_\alpha^- .
\]
Square and sum over at most \(2^h\) words. For \(h\ge2\) the resulting
norm is bounded by \(C_p2^{h/2+2h-8q(H+1)}\). Including the two
short cases we obtain
\begin{equation}\label{bad}
 \norm{\left(\sum_\alpha (a_\alpha^{(2)})^2\right)^{1/2}}_{L^2(\lambda)}
 \le C_p .
\end{equation}
For the first set put \(b_\alpha^*=b_\alpha^0+2^{-2h}\).
Lemma~\ref{prior} gives \(\sum_\alpha b_\alpha^*\le2+2^{-h}\le3\)
and \(b_\alpha\le C b_\alpha^*\) there. As \(b_\alpha^*\le2\),
one common \(C_p\) makes \(u_\alpha=a_\alpha^{(1)}/C_p\) satisfy
the following inequalities on the whole mark space, with zero
on the complement of the first set.
\begin{equation}\label{threegood}
 u_\alpha\le\min\{P_\alpha^{-1/q},\
 Q_\alpha^\delta\sqrt{e_\alpha},\
 (b_\alpha^*)^\delta e_\alpha^{1/q}\}.
\end{equation}

\begin{lemma}\label{pack}
Uniformly in \(W,h\),
\begin{equation}\label{good}
 \norm{\left(\sum_\alpha(a_\alpha^{(1)})^2\right)^{1/2}}_{L^q(\lambda)}
 \le C_p\,2^{\beta h}.
\end{equation}
\end{lemma}
\begin{proof}
The third estimate in \eqref{threegood} gives
\[
 \sum_\alpha\int u_\alpha^q\dd\lambda
 \le3\sum_\alpha(b_\alpha^*)^{q\delta}
 \le C_p2^{h(1-q\delta)_+}=C_p2^{q\beta h}.
\]
Indeed \(q\delta=q/2-1\) and \(q\beta=(1-q\delta)_+\).
For \(q<4\) use concavity on \(2^h\) terms. For \(q\ge4\)
bound the power sum by \((\sum_\alpha b_\alpha^*)^{q\delta}\).
For \(h\le1\) the vector has at most two entries, so this proves
\eqref{good}.

Suppose \(h\ge2\). Passing directly from the scalar \(q\)-th
powers to the Euclidean norm could cost a factor \(2^{h\delta}\).
We use \eqref{gaps} to avoid that loss. For a nonfinal sibling
pair \(\tau\) write
\(v_\alpha=u_\alpha\ind_{\{u_\alpha\le P(\tau')^{-1/q}\}}\).
Take \(v_\alpha=0\) for the final pair. On a nonfinal pair
estimate two powers by the second bound of \eqref{threegood}
and the remaining \(q-2\) powers by the cutoff.
As \(\int e_\alpha\dd\lambda\le3\) and \(2\delta=(q-2)/q\),
\[
 \int v_\alpha^q\dd\lambda\le
 3Q(\tau)^{2\delta}P(\tau')^{-(q-2)/q}
 =3(Q(\tau)/P(\tau'))^{2\delta}.
\]
Thus \(\|v_\alpha\|_{L^q(\lambda)}\le3^{1/q}2^{-16(H+1)}\)
by \eqref{gaps}. The sum of these norms is uniformly bounded
since \(h\le H-|w|\).

At any fixed mark, let \(\tau\) be the first pair with some nonzero
\(\tilde u_\alpha=u_\alpha-v_\alpha\), if any. Unless it is the last
pair its largest remaining value exceeds \(P(\tau')^{-1/q}\).
All subsequent pair maxima are bounded in order by
\(P(\tau')^{-1/q},\,2^{-1}P(\tau')^{-1/q},\,2^{-2}P(\tau')^{-1/q},\ldots\)
by the first bound in \eqref{threegood} and \eqref{gaps}.
Thus, for \(M=\max_\alpha\tilde u_\alpha\),
\[
 \sum_\alpha\tilde u_\alpha^2
 \le 2 M^2\left(1+\sum_{j\ge0}4^{-j}\right).
\]
The same inequality holds if the first surviving pair is the
last, or all entries vanish. Since \(M^q\le\sum_\alpha u_\alpha^q\),
we obtain
\[
 \norm{\left(\sum_\alpha u_\alpha^2\right)^{1/2}}_{L^q(\lambda)}
 \le \sqrt{6}\left(\sum_\alpha\int u_\alpha^q\dd\lambda\right)^{1/q}
      +\sum_\alpha\|v_\alpha\|_{L^q(\lambda)} .
\]
Here we used the triangle inequality in the two norms and
\((\sum_\alpha v_\alpha^2)^{1/2}\le\sum_\alpha v_\alpha\).
The scalar estimate and the bound on the removed terms give
\eqref{good} after restoring the factor \(C_p\).
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{treesep}]
Write \(a_{W,\alpha}\) for \(a_\alpha\) to show the dependence
on the group \(W\), and use the same convention for its two parts.
Multiply \eqref{agg} by \(R_i\), use \(\|x_i\|\le1\), take
expectations and sum in \(i\). For \(r\) in the support of \(\mu\),
Cauchy--Schwarz with the probability average over time and past gives
\[
 \frac1n\sum_i\E_r
 \left(\sum_{W,\alpha} A_{i,W,\alpha}^2\right)^{1/2}
 \le \left(\sum_W Z_W^2\sum_\alpha a_{W,\alpha}(r)^2\right)^{1/2}.
\]
Here \(|\alpha|=h\). The factor \(Z_W^2\) reverses the normalization
in \(\mathcal M_r\), so the squared term on the right for each
\(W,\alpha\) is precisely \(n^{-1}\sum_i\E_r A_{i,W,\alpha}^2\).
The same mark law at every time lets us integrate this single
estimate against \(R(r)\dd\lambda(r)=nR(r)\dd\mu(r)\).
Thus the cost at depth \(h\) is bounded by
\[
 C\gamma^h\int R(r)
 \left(\sum_W Z_W^2\sum_{|\alpha|=h}a_{W,\alpha}(r)^2\right)^{1/2}\dd\lambda(r).
\]
Use the triangle inequality inside the integral to separate
\(a_{W,\alpha}^{(1)}\) and \(a_{W,\alpha}^{(2)}\).
For the first part, apply H\"older with exponents \(p,q\) and use
\(\|\sqrt{F}\|_q^2=\|F\|_{q/2}\) for \(F\ge0\).
Minkowski in \(L^{q/2}(\lambda)\), valid since \(q>2\), bounds
the integral by
\[
 \|R\|_{L^p(\lambda)}
 \left(\sum_W Z_W^2
 \norm{\sum_\alpha(a_{W,\alpha}^{(1)})^2}_{L^{q/2}(\lambda)}\right)^{1/2}
 \le C_p2^{\beta h}
\]
by \eqref{good}, \eqref{normal} and \(\sum_W Z_W^2\le1\).
For the second part Cauchy--Schwarz bounds the integral by
\[
 \|R\|_{L^2(\lambda)}
 \left(\sum_W Z_W^2\int\sum_\alpha
       (a_{W,\alpha}^{(2)})^2\dd\lambda\right)^{1/2}\le C_p
\]
by \eqref{normal} and \eqref{bad}. Add the initial prefix term to get
\[
 \E\|S\|\le1+C_p\sum_{h\ge0}\gamma^h(1+2^{\beta h})<\infty .
\]
The series converges since \(2^\beta\gamma<1\). Its bound
is independent of the number and heights of the trees, the horizon
and the mark law. Restore the discarded large radii at cost at
most \(1\), then undo the normalization by multiplying by
\((n\E\rho_1^p)^{1/p}\). When the latter is zero the sum vanishes.
For arbitrary directions in \(X\), let \(\Pi_M\) be projection
onto its first \(M\) summands. Each \(\Pi_M x_i\) is measurable
with respect to the same history and has norm at most one.
The projected sum equals the projection of the sum, and
\(\|\Pi_M x\|^2=\sum_{H=1}^M\|x_H\|_{X_H}^2\uparrow\|x\|^2\).
Monotone convergence and the uniform finite-sum bound now prove
\eqref{rad} on \(X\).
Together with \eqref{fail} this proves the theorem.
\end{proof}

The same deterministic sizes explain why the common law in
\eqref{rad} matters. If the radius laws could vary with time and
the right side were \(C(\sum_i\E R_i^p)^{1/p}\), one could take
\(R_l=\|d_l\|\) and the predictable unit directions
\(e_{l,\xi_{<l}}/\|e_{l,\xi_{<l}}\|\) in \eqref{fail}. The resulting
estimate would fail even for deterministic radii.
\Needspace{25\baselineskip}
\pdfbookmark[1]{Version history and verification}{methods}
\section*{Version history and verification}
This paper revises \href{https://hexagonmath.org/2612.12939v1}{Hexagon
2612.12939v1}, circulated as \emph{Banach-valued strong laws under
sublinear expectations: critical exponents and endpoint geometry}.
The earlier version also treats finite direct sums, capacities,
mean uncertainty and complete moment convergence. Those results
remain available in the first version. This revision focuses on
attainable upper limits, maximal probabilities and the geometry
of the strong law.

\smallskip\noindent\textbf{Formal verification.}
The original Lean~4.36.0 project treats the 26 numbered statements
of that preprint. Its extension covers the attaining law and
the maximal-series threshold in Theorem~\ref{fixed}, the weak-law
comparison and the coordinate-axis examples, including both
outcomes at equality.

Some arguments differ. Lean obtains the pathwise upper bound
from summability above the threshold at \(r=1\), proved by
dyadic truncation. Here we first prove the upper bound on
geometric grids. In Section~\ref{sec:axes} we use the central
limit theorem for fast exit, whereas Lean uses a direct
random-walk estimate. The kernel checks the statements and
proofs encoded in Lean. Their correspondence with the text,
the individual steps of the written proofs and the comparisons
with the literature require separate review.

\Needspace{6\baselineskip}
\pdfbookmark[1]{Declarations}{disclosures}
\section*{Declarations}
\noindent\textbf{Use of artificial intelligence.}
The manuscript grew out of the author's research notes.
The author used OpenAI Codex for mathematical development, including
proof suggestions, counterexamples, reference checks, preparation
and testing of Lean code, and drafting and revising the English text.
For this revision Codex (GPT-6) compared related manuscripts,
proposed the sharp formulation and proof of Theorem~\ref{fixed},
developed the comparisons in Section~\ref{sec:classical} and the
examples and proofs in Section~\ref{sec:axes}, reviewed and
revised proofs throughout, extended the Lean development and
assisted with finite checks of Appendix~\ref{sec:tree} and
preparation of a separate guide to the formalization.

\smallskip\noindent\textbf{Data and code availability.}
The results are theoretical and use no empirical data. The Lean
source files and verification guide are not included in this
version. All proofs in the paper are independent of the code.
\Needspace{7\baselineskip}
\pdfbookmark[1]{References}{bibliography}

\end{document}